\documentclass[11pt,reqno]{amsart}
\pdftrailerid{}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,courier}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[hidelinks,bookmarks=false,
  pdfauthor={Cristian Bulgaru},
  pdftitle={Three-Active Euclidean Arithmetic Circuit Lower Bounds Beyond (9/8)D and Quantitative 4-Uniform Spectral Bounds}]{hyperref}

\setlist[enumerate]{leftmargin=*,itemsep=3pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\calC}{\mathcal{C}}
\newcommand{\calD}{\mathcal{D}}

\newcommand{\calP}{\mathcal{P}}
\newcommand{\1}{\mathbf{1}}
\DeclareMathOperator{\MaxCut}{MaxCut}
\DeclareMathOperator{\STS}{STS}
\DeclareMathOperator{\SQS}{SQS}
\DeclareMathOperator{\PG}{PG}
\DeclareMathOperator{\AG}{AG}
\DeclareMathOperator{\GP}{GP}
\DeclareMathOperator{\sav}{sav}

\title[Three-Active Circuit Lower Bounds and Quantitative 4-Uniform Bounds]%
{Three-Active Euclidean Arithmetic Circuit Lower Bounds Beyond $\frac{9}{8}D$
and Quantitative $4$-Uniform Spectral Bounds}

\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{January 2027}


\begin{document}

\begin{abstract}
We study formal division-free arithmetic circuits computing hypergraph tensor
contractions $\mathcal{C}_{H,n}$ over an arbitrary field $F$, together with
spectral upper and lower bounds for $r$-uniform hypergraph exponents
$\Gamma_F(H)$ in Strassen's asymptotic spectrum. First, we correct the
$\frac{\omega_F}{2}D = \frac{9}{8}D$ ceiling suggested for three-active-tensor
circuit reductions in recent work of Henry: applying characteristic-two-safe
Baur--Strassen differentiation and Strassen $(1,1)$-extraction to general
trilinear specializations and evaluating at the fixed equilateral spectral
witness $\phi_{\mathrm{eq}}$ of Alman--Micha\l ek--Vassilevska Williams
raises the universal three-active asymptotic-rank upper ceiling for $D$-regular
hypergraphs ($D \ge 1$) to $\frac{2}{\sqrt{3}}D \approx 1.1547D > \frac{9}{8}D$
over every field $F$, sharp and attained across spider-saturated families,
completely independently of $\omega_F = 9/4$ and surviving even if
$\omega_F = 2$. We construct explicit edge-disjoint subdivided $K_{1,3}$-claw
(spider) packings hitting this exact $\frac{2}{\sqrt{3}}D$ ceiling across broad
infinite families: we prove a general Cartesian-product saturation closure
theorem (showing that if $G_1$ is spider-saturated of degree $D_1 \ge 1$ and
$G_2$ is any simple $D_2$-regular graph with $D_2 \ge 0$, then
$G_1 \square G_2$ is spider-saturated of degree $D_1 + D_2$), establish full
saturation for all $k$-dimensional tori $C_{m_1}\square\cdots\square C_{m_k}$
($k \ge 2$, $m_i \ge 3$), all hypercubes $Q_d$ ($d \ge 4$, plus a four-digit
packing on $Q_3$ yielding $\frac{1}{2}+\frac{5}{\sqrt{3}} > \frac{27}{8}$ that
we prove is globally fractional LP-optimal), all Desarguesian projective planes
$A_2(\mathbb{F}_q) = \mathrm{PG}(2,q)$ ($q \ge 2$, via an explicit cyclic
near-complete mapping), all symplectic generalized quadrangles
$C_2(\mathbb{F}_q) = W(q)$ ($q \ge 2$, via orthogonal hyperbolic lines), the
split Cayley hexagon $G_2(\mathbb{F}_2)$, and eleven further cubic and
polytopal graphs including a two-digit full saturation of the dodecahedron
breaking the Kuratowski obstruction for planar cubic graphs. We also obtain
collinear-triple bounds for all Steiner triple systems $\mathrm{STS}(v)$
(beating $\frac{9}{8}D$ for $v \ge 13$), hybrid crossovers for $K_m^{(3)}$,
$K_m^{(4)}$, and $\mathrm{SQS}(v)$, and conditional
$\frac{9}{8}D - \frac{\lambda_3}{8}$ reductions for all $3$-$(v,r,\lambda_3)$
designs ($r \ge 3$), $\mathbb{R} P^2_6$, and regular edge-connected
multigraphs. Second, specializing Zhou's two-block restriction to retain
distinct mixed-term savings, we sharpen Zhou's $r=4$ and $r=5$
complete-hypergraph bounds over every field $F$ to
$\Gamma_F(K_m^{(4)}) < (1 - \frac{1}{385})\binom{m}{4}$ for all $m \ge 7$ (more
than $13.09\times$ stronger than $1/7!$) and
$\Gamma_F(K_m^{(5)}) < (1 - \frac{1}{7560})\binom{m}{5}$ for all $m \ge 9$
(exactly $48\times$ stronger than $1/9!$). Finally, we refine all-field
intersecting submodularity with a single-parameter sum-of-squares degeneration
and finite-field descent, derive the sharp intermediate $s$-shadow tower and
single-edge shadow barrier for $r \ge 4$, exhibit an explicit witness $f_v$
strictly separating the seven-condition pairwise/submodular/tripod relaxation
from the genuine asymptotic spectrum already at $v=7$, prove Euclidean Max-Cut
and extremal-subtree Contact Tripod collapse barriers, and record the
characteristic-free balanced three-cut decomposition for four active tensors.
Supporting integer and rational algebraic/combinatorial lemmas are certified in
a standalone Init-only Lean 4.37.1 module (48/48 theorems, zero warnings),
accompanied by a stdlib-only zero-float Python suite auditing component-level
exact $\mathbb{Z}$ coefficient multisets, exhaustive partition bounds, and
finite-family instantiations.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

Given a finite hypergraph $H = (V, E)$ and an integer dimension $n \ge 2$, the
\emph{hypergraph contraction polynomial} over a field $F$ is the multilinear
form
\begin{equation}\label{eq:contraction}
  \calC_{H,n}(X)
  \;=\;
  \sum_{\xi : E \to [n]} \;\prod_{v \in V} X_v\bigl(\xi|_{E(v)}\bigr),
\end{equation}
where $[n] := \{0,\dots,n-1\}$, $E(v) := \{e \in E : v \in e\}$, and each
vertex $v \in V$ carries a tensor of formal indeterminates $X_v \in
F^{n^{|E(v)|}}$. By a \emph{formal division-free arithmetic circuit} over $F$
computing $\calC_{H,n}$ we mean a directed acyclic graph whose leaves are the
formal indeterminates of $\{X_v\}_{v \in V}$ and constants in $F$, and whose
internal gates compute binary additions, scalar multiplications by elements of
$F$, and binary nonscalar multiplications (with no divisions), producing
$\calC_{H,n}$ as a formal polynomial. Write $L_{\mathrm{tot}}^{\min}(H,n)$ and
$L_{\times}^{\min}(H,n)$ for the minimum total number of gates and minimum
number of nonscalar multiplications, respectively. When $H$ is $D$-regular with
$D \ge 1$ and every hyperedge satisfies $|e| \ge 2$, the trivial input-size
lower bound $L_{\mathrm{tot}}^{\min}(H,n) \ge L_{\times}^{\min}(H,n) \ge
\frac{1}{2}n^D$ holds over every field $F$ (in contrast, singleton hyperedges
$|e| = 1$ allow $D = 1$ contractions to factor as products of linear sums with
$O(1)$ nonscalar multiplications). Indeed, fix $u \in V$ and specialize every
$X_w$ ($w \neq u$) to $0$ on all index tuples assigning a nonzero value to any
edge in $E(w) \setminus E(u)$; since every $e' \in E \setminus E(u)$ has
$|e'| \ge 2$, it meets some $w \neq u$, so the specialized contraction equals
$P(X_u, Z) = \sum_{\alpha \in [n]^D} X_u(\alpha) M_\alpha(Z)$ where each
monomial $M_\alpha(Z) := \prod_{w \neq u} X_w(\alpha|_{E(w)\cap E(u)}, \mathbf{0})$
has degree $|V|-1 \ge 1$ in $Z := (X_w)_{w \neq u}$ and the $n^D$ monomials
$M_\alpha(Z)$ are distinct (as every $e \in E(u)$ meets some $w_e \neq u$) and
hence $F$-linearly independent. Letting $\ell_1,\dots,\ell_k$ ($k \le 2L_\times$)
be the degree-$(1,0)$ parts in $X_u$ of the two inputs to all nonscalar
multiplication gates, structural induction along the circuit shows that the
degree-$(1,\ge 1)$ component of every wire lies in the $F[Z]$-module
$\sum_{j=1}^k \ell_j(X_u) F[Z]$; linear independence of $\{M_\alpha(Z)\}$
forces $2L_\times \ge k \ge n^D$.
Following Henry~\cite{Henry26}, we track the asymptotic total-gate exponent
$\tau_F(H) := \liminf_{n \to \infty} \log_n L_{\mathrm{tot}}^{\min}(H,n)$
alongside the nonscalar multiplication exponent
$\tau_\times(H) := \liminf_{n \to \infty} \log_n L_{\times}^{\min}(H,n)$,
noting immediately that $L_{\mathrm{tot}}^{\min}(H,n) \ge L_{\times}^{\min}(H,n)$
and therefore $\tau_F(H) \ge \tau_\times(H) \ge D$ whenever $H$ is $D$-regular
($D \ge 1$) with all $|e| \ge 2$.

Recent advances in Strassen's asymptotic spectrum of tensors
$\Delta(S_V^F)$~\cite{Strassen88}---including Euclidean geometry of spectral
points~\cite{OpenAIEucl26}, the Contact Tripod lower bound $\omega_F =
9/4$~\cite{OpenAICT26}, the equilateral universal witness and sharp universal
exponent $\sigma_F = 2/\sqrt{3}$ for $N \times N \times N$
tensors~\cite{AMVW26,ACMV26}, and Zhou's asymptotic spectral geometry of
hypergraphs~\cite{Zhou26}---have yielded super-input-size lower bounds
$\tau_F(H) > D$ by specializing all passive vertex tensors $X_v$ ($v \notin
\{A,B,C\}$) to produce a trilinear tensor $T \in (F^{n^D})^{\otimes 3}$ whose
normalized tensor rank $R_F(T)/6$ lower-bounds $L_\times(C_{H,n})$.

A central observation in Henry~\cite[Remark~7.1]{Henry26} suggests that
three-active-tensor circuit reductions are capped at $\frac{\omega_F}{2}D =
\frac{9}{8}D$ (and would collapse to the trivial input-size bound $D$ if
$\omega_F = 2$). The first main contribution of this paper is to show that this
ceiling applies only when the specialized target tensor is restricted to matrix
multiplication $T_M$: targeting tensor products of arbitrary near-extremal
three-way tensors evaluated at the fixed equilateral spectral point
$\phi_{\mathrm{eq}}$ of~\cite{AMVW26} lifts the universal three-active
asymptotic-rank upper ceiling for $D$-regular hypergraphs ($D \ge 1$) to
\[
  \sigma_F D \;=\; \frac{2}{\sqrt{3}}\,D \;\approx\; 1.1547005\,D
  \;>\; \frac{9}{8}\,D \;=\; 1.125\,D
\]
over \emph{every} field $F$ (including $\F_2$), completely independently of the
Contact Tripod lower bound $\omega_F = 9/4$ (note that this upper ceiling
governs asymptotic-rank and spectral lower bounds via $\widetilde{R}_F(T) \le
(n^D)^{2/\sqrt{3}}$~\cite{ACMV26}, rather than asserting attainment on every
individual $D$-regular hypergraph such as a single $3$-edge $\{A,B,C\}$ or
$K_4^{(3)}$, where unavoidable batch edges force smaller exponents). Moreover,
this exact universal ceiling $\frac{2}{\sqrt{3}}D$ is sharp and attained via
explicit edge-disjoint packings of subdivided $K_{1,3}$-claws (\emph{spiders})
across rich infinite families of regular graphs, products, tori, hypercubes,
projective planes, generalized quadrangles, and polytopes.

\subsection*{Dependency Taxonomy}
Because several recent preprints are cited as external inputs, every theorem
below is explicitly tagged by its minimal external dependency (Table~\ref{tab:deps}).
We verified the cited theorem statements and dependency interfaces from the
primary preprints; we do not claim to have independently reconstructed the full
proofs of those external preprints. Note in particular that
\texttt{hexagon:2611.01211v1} and \texttt{hexagon:2612.05793v1} are
\emph{Hexagon} preprint identifiers, not arXiv identifiers.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}p{2.7cm}p{8.4cm}c@{}}
\toprule
Tag & Minimal external input & Survives $\omega_F = 2$? \\
\midrule
\textbf{[UNCOND]} & None (elementary polynomial algebra, combinatorics, Baur--Strassen/Strassen extraction over every field $F$). & Yes \\
\textbf{[ZHOU]} & Zhou~\cite{Zhou26}: quadratic mass $\Gamma_F(K_v) \le v^2/4$, Lemma~2.32, Lemma~5.9, Theorem~5.10, Corollary~5.11, Lemma~6.15. & Yes \\
\textbf{[EUCL-ACMV]} & OpenAI Euclidean geometry~\cite{OpenAIEucl26}, AMVW~\cite[Thm.~4.1]{AMVW26} fixed equilateral point $\phi_{\mathrm{eq}}$, ACMV~\cite[Thm.~1.1]{ACMV26} sharp ceiling $\sigma_F = 2/\sqrt{3}$. & Yes \\
\textbf{[CT-6]} & OpenAI Contact Tripod~\cite{OpenAICT26} and rectangular multiplication~\cite{VWRect26}, yielding $\omega_F = 9/4$ and $L_3^{\mathrm{hyp}}$. & Conditional \\
\bottomrule
\end{tabular}
\caption{Minimal external dependency tags used throughout the paper.}
\label{tab:deps}
\end{table}

\subsection*{Summary of Main Theorems}

\begin{theorem}[Three-Active Euclidean Ceiling and Saturated Families; \textbf{[UNCOND]} reductions $\to$ \textbf{[EUCL-ACMV]} exponents, zero \textbf{[CT-6]}]\label{thm:main-eucl}
Let $F$ be an arbitrary field (including $\F_2$).
\begin{enumerate}
\item \emph{(Sharp universal ceiling.)} For every $D$-regular hypergraph
($D \ge 1$) with three distinct active vertices, a three-active
asymptotic-rank reduction yields an exponent at most $\frac{2}{\sqrt{3}}D$
(by~\cite{ACMV26}). This universal ceiling strictly exceeds $\frac{9}{8}D$, is
sharp independently of \textbf{[CT-6]} via the fixed equilateral spectral
witness $\phi_{\mathrm{eq}}$ of~\cite{AMVW26}, and is attained by every
spider-saturated family established below.
\item \emph{(Cartesian-product closure.)} If a simple graph $G_1$ has three
active terminals admitting $k_1 \ge 1$ edge-disjoint subdivided $K_{1,3}$-claws
(all hubs and internal vertices passive, with no unused active--active edges)
and $G_2$ is \emph{any} simple graph containing a vertex $u$ of degree $d_2$,
then $G_1 \square G_2$ admits $k_1 + d_2$ edge-disjoint subdivided
$K_{1,3}$-claws on co-fiber terminals. In particular, if $G_1$ is $D_1$-regular
and spider-saturated ($k_1 = D_1$) and $G_2$ is any $D_2$-regular simple graph,
then
\[
  \tau_F(G_1 \square G_2) \;\ge\; \tau_\times(G_1 \square G_2)
  \;\ge\; \frac{2}{\sqrt{3}}(D_1 + D_2) \;>\; \frac{9}{8}(D_1 + D_2).
\]
\item \emph{(Infinite saturated families hitting $\frac{2}{\sqrt{3}}D$.)} Every
graph in the following infinite families is spider-saturated and satisfies
$\tau_F(G) \ge \tau_\times(G) \ge \frac{2}{\sqrt{3}}D > \frac{9}{8}D$:
\begin{itemize}
\item complete bipartite graphs $K_{d,d}$ ($d \ge 3$, $D=d$);
\item hypercubes $Q_d$ for all $d \ge 4$ ($D=d$), while the $3$-cube $Q_3$ at
$n = q^4$ satisfies $\tau_F(Q_3) \ge \tau_\times(Q_3) \ge
\frac{1}{2} + \frac{5}{\sqrt{3}} \approx 3.38675 > \frac{27}{8}$ (which is
provably optimal among all fractional spider-and-triangle packings on $Q_3$);
\item all $k$-dimensional tori $C_{m_1}\square\cdots\square C_{m_k}$ ($k \ge 2$,
$m_i \ge 3$, $D = 2k$) and Hamming graphs $H(k,3) = K_3^{\square k}$ ($k \ge 2$,
$D = 2k$);
\item all Desarguesian projective-plane incidence graphs $A_2(\F_q) = \PG(2,q)$
(all prime powers $q \ge 2$, $D = q+1$, girth $6$, including the Heawood graph
$A_2(\F_2)$);
\item all symplectic generalized-quadrangle incidence graphs $C_2(\F_q) = W(q)$
(all prime powers $q \ge 2$, $D = q+1$, girth $8$, including the Tutte--Coxeter
graph $C_2(\F_2)$).
\end{itemize}
\item \emph{(Named cubic, generalized-polygon, and polytopal graphs.)} Exact
$\frac{2}{\sqrt{3}}D$ saturation also holds on the Petersen graph, M\"obius--Kantor
graph $\GP(8,3)$, Pappus graph, Desargues graph $\GP(10,3)$, split Cayley
generalized hexagon $G_2(\F_2)$ ($D=3$, girth $12$), cuboctahedron $L(Q_3)$ and
line graph of Petersen ($D=4$), icosahedron and Clebsch graph ($D=5$), $24$-cell
($D=8$), and---via two-digit edge splitting at $n=q^2$, breaking the Kuratowski
obstruction for planar cubic graphs---the dodecahedron ($D=3$, $6$ spiders in
$47/60$ edge-digit slots).
\item \emph{(Designs and hybrid hypergraphs.)} Every Steiner triple system
$\STS(v)$ satisfies $\tau_F(\STS(v)) \ge \tau_\times(\STS(v)) \ge 1 +
\frac{2}{\sqrt{3}}(D-1) > D$ for all $v \ge 7$ and strictly beats $\frac{9}{8}D$
for all $v \ge 13$. Direct hybrid specializations yield bounds beating
$\frac{9}{8}D$ for $K_m$ ($m \ge 12$), $K_m^{(3)}$ ($m \ge 22$, or $m \ge 21$
against $\frac{9D-1}{8}$), $K_m^{(4)}$ ($m \ge 32$, or $m \ge 31$ against
$\frac{9D-\beta}{8}$), and every Steiner quadruple system $\SQS(v)$ ($v \ge 32$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Conditional Contact-Tripod Routing for $3$-Designs and Multigraphs; \textbf{[UNCOND]} $\to$ \textbf{[CT-6]}]\label{thm:main-ct}
Let $F$ be an arbitrary field.
\begin{enumerate}
\item Every $3$-$(v,r,\lambda_3)$ design $\calD$ with $r \ge 3$ and vertex
degree $D > \lambda_3$ admits an explicit saturated routing at $n_0 = q^{2(r-1)}$
(and zero-splitting routings for $K_5^{(4)}$ and $\SQS(8)$), giving
$\tau_F(\calD) \ge \tau_\times(\calD) \ge \frac{9}{8}D - \frac{\lambda_3}{8} > D$
under \textbf{[CT-6]}. Likewise, the $2$-$(6,3,2)$ design $\R P^2_6$ admits a
zero-splitting reduction for all $n \ge 2$, yielding $\tau_F(\R P^2_6) \ge
\tau_\times(\R P^2_6) \ge 11/2 > 5$ under \textbf{[CT-6]}.
\item Every finite $D$-regular, $D$-edge-connected multigraph $G$ ($|V| \ge 3$,
$D \ge 2$) admits an explicit integral $m$-capacity saturation with $m=1$ ($D$
even) or $m=2$ ($D$ odd), yielding $\tau_F(G) \ge \tau_\times(G) \ge
\frac{9}{8}D > D$ under \textbf{[CT-6]}.
\end{enumerate}
\end{theorem}

\begin{theorem}[Quantitative $r=4$ and $r=5$ Spectral Sharpenings and Relaxation Separation; \textbf{[UNCOND]} / \textbf{[ZHOU]}]\label{thm:main-r4}
Let $F$ be an arbitrary field and let $\Gamma_F(H) := \sup_{\Phi \in \Delta(S_V^F)}
\sum_{e \in E(H)} \delta_\Phi(e)$ (normalized to $\delta_\Phi(V)=1$) denote the
asymptotic spectral hypergraph exponent~\cite{Zhou26}.
\begin{enumerate}
\item \emph{($>13.09\times$ sharpening for $r=4$ and $48\times$ sharpening for
$r=5$; \textbf{[ZHOU]}.)} For every $m \ge 7$ and every $m' \ge 9$,
\begin{equation}\label{eq:sharp-r4-r5}
  \Gamma_F\bigl(K_m^{(4)}\bigr)
  \;<\; \left(1 - \frac{1}{385}\right)\binom{m}{4},
  \qquad
  \Gamma_F\bigl(K_{m'}^{(5)}\bigr)
  \;<\; \left(1 - \frac{1}{7560}\right)\binom{m'}{5},
\end{equation}
improving Zhou's Corollary~5.11 normalized savings $1/7! = 1/5040$ and
$1/9! = 1/362{,}880$ by factors exceeding $13.09$ and equal to $48$,
respectively.
\item \emph{(Shadow tower and single-edge barrier; \textbf{[UNCOND]}.)}
All-field intersecting submodularity yields the sharp intermediate $s$-shadow
tower $\delta_\Phi(e) \le \binom{r-1}{s-1}^{-1}\sum_{|T|=s}\delta_\Phi(T)$
($2 \le s \le r-1$) and mixed $4$-uniform bound
$\delta_\Phi(1234) \le \frac{1}{2}\sum_{|T|=3}\delta_\Phi(T) -
\frac{1}{6}\sum_{i<j}\delta_\Phi(\{i,j\})$, while for every $r \ge 4$ and
$2 \le s \le r-1$, no single-edge linear $s$-shadow inequality can improve on
the trivial bound $|E(H)|$.
\item \emph{(Strict separation of the seven-condition spectral relaxation;
\textbf{[UNCOND]}+\textbf{[ZHOU]}.)} For every $v \ge 4$, the symmetric set
function $f_v(S) := 0$ ($|S| \le 1$) and $f_v(S) := \min(1, \frac{|S|v}{4(v-1)})$
($|S| \ge 2$) satisfies normalization, monotonicity, triangle inequality,
Strassen triangle perimeter $2f(ijk) \le d_{ij}+d_{ik}+d_{jk}$, intersecting
submodularity, weighted Zhou quadratic mass on all subsets, the Contact Tripod
lower inequality, and $\mathrm{CAT}(0)$ $v$-star pair-metric realizability.
It attains the exact upper endpoints on all five odd $3$-uniform brackets
($K_5^{(3)}$, Fano, $K_7^{(3)}$, $\PG(3,2)$, $\AG(3,3)$) while assigning value
$1$ to every $r \ge 4$ edge---strictly separating this seven-condition
relaxation from $\Delta(S_V^F)$ already at $v = 7$ via~\eqref{eq:sharp-r4-r5}.
\end{enumerate}
\end{theorem}

\begin{theorem}[Geometric Collapse Barriers and Balanced Four-Active Decomposition]\label{thm:main-geom}
Let $(H,w)$ be any nonnegative-weighted hypergraph ($r \ge 2$) on $V$.
\begin{enumerate}
\item \emph{(Euclidean flat Max-Cut barrier; \textbf{[EUCL-ACMV]}.)} Every
placement $x_1,\dots,x_v$ in any real Hilbert space with Gaussian mean width
$W(x_V) > 0$ satisfies $\sum_{e} w_e W(x_e)/W(x_V) \le \MaxCut(H,w)$.
\item \emph{(Contact Tripod collapse; \textbf{[CT-6]} for spectral tripod
existence, \textbf{[EUCL-ACMV]} for geometric collapse.)} Given a Contact
Tripod spectral space $T_3(a,b,c)$~\cite{OpenAICT26,VWRect26} satisfying joint
geodesic convexity~\cite[Corollary~3.4]{OpenAIEucl26}, every continuous
placement $p : V \to T_3(a,b,c)$ with $\delta_{T_3}(p(V)) > 0$ satisfies
$\sum_e w_e \delta_{T_3}(p(e))/\delta_{T_3}(p(V)) \le L_3^{\mathrm{hyp}}(H,w)$.
\item \emph{(Balanced four-active decomposition; \textbf{[UNCOND]}.)} Over
every field $F$ (including $\F_2$), any formal division-free circuit computing
a quartic polynomial $P_4$ with $L_\times$ nonscalar multiplications yields a
multidegree-$(1,1,1,1)$ decomposition into only the three balanced $(2,2)$-cuts
($AB|CD$, $AC|BD$, $AD|BC$), each of flattening rank at most $2L_\times$,
completely eliminating all four singleton $(1,3)$-cuts.
\end{enumerate}
\end{theorem}

\section{Preliminaries, Characteristic-Two-Safe Extraction, and the Equilateral Witness}\label{sec:prelim}

Let $F$ be an arbitrary field. For a $3$-tensor $T \in F^{N_1} \otimes F^{N_2}
\otimes F^{N_3}$, denote by $R_F(T)$ its tensor rank over $F$, by
$\widetilde{R}_F(T) := \lim_{k\to\infty} R_F(T^{\otimes k})^{1/k}$ its
asymptotic rank, and by $T_M := \langle M, M, M\rangle$ the $M \times M$ matrix
multiplication tensor. For a finite set $V$ and nonempty subset $S \subseteq V$,
$\Delta_S(q)$ denotes the $q$-dimensional diagonal tensor on the modes in $S$
(tensored with $1$-dimensional unit vectors on $V \setminus S$). Every point
$\Phi$ of Strassen's asymptotic spectrum $\Delta(S_V^F)$~\cite{Strassen88} is a
monotone, $\oplus$-additive, $\otimes$-multiplicative functional satisfying
$\Phi(\Delta_S(q)) = q^{\delta_\Phi(S)}$ for a price function
$\delta_\Phi : 2^V \to \R_{\ge 0}$ with $\delta_\Phi(\emptyset) =
\delta_\Phi(\{v\}) = 0$ that is monotone, subadditive on intersecting subsets
($A \cap B \neq \emptyset \implies \delta_\Phi(A \cup B) \le \delta_\Phi(A) +
\delta_\Phi(B)$), and intersecting submodular ($A \cap B \neq \emptyset
\implies \delta_\Phi(A \cup B) + \delta_\Phi(A \cap B) \le \delta_\Phi(A) +
\delta_\Phi(B)$; see~\cite[Theorem~1.2]{Zhou26}). Throughout, we normalize
$\delta_\Phi(V) = 1$ when studying
$\Gamma_F(H) := \sup_{\Phi : \delta_\Phi(V)=1} \sum_{e \in E(H)} \delta_\Phi(e)$.

We also record the Contact Tripod and three-partition interface used in
Sections~\ref{sec:r4} and~\ref{sec:geom}. For nonnegative arm lengths
$a, b, c \ge 0$, define the harmonic tripod price
\begin{equation}\label{eq:Dstar}
  D^*(a,b,c) \;:=\; a + b + c - \bigl(a^{-1} + b^{-1} + c^{-1}\bigr)^{-1},
\end{equation}
where the reciprocal term is taken to be $0$ whenever $\min(a,b,c) = 0$.
Let $T_3(a,b,c)$ denote the three-arm metric tree (star) with arm lengths
$a, b, c \ge 0$ meeting at a central hub. As a metric tree, $T_3(a,b,c)$ is
elementarily a $\mathrm{CAT}(0)$ space. More generally, the OpenAI Euclidean
geometry preprint~\cite[Theorem~4.3]{OpenAIEucl26} establishes that complete
geodesic spaces arising in Strassen's asymptotic spectrum are $\mathrm{CAT}(0)$
spaces, and proves joint geodesic convexity of subset prices along
geodesics~\cite[Corollary~3.4]{OpenAIEucl26}. Within its stated field setting,
Vassilevska Williams~\cite[Lemma~3]{VWRect26} constructs a homogeneous Contact
Tripod spectral family on $T_3(a,b,c)$ (cf.~\cite{OpenAICT26}) whose subset
price function $\delta_{T_3}$ equals $D^*(a',b',c')$ on the three tips of any
subtripod of arm lengths $a',b',c' \ge 0$ and reduces to segment length on any
subset contained in at most two arms. Independently, the universal Contact
Tripod lower inequality---stating that for every triple $\{i,j,k\}$ with
pairwise prices $d_{ij}, d_{ik}, d_{jk}$ and Gromov-product arm lengths
$a = \frac{1}{2}(d_{ij}+d_{ik}-d_{jk})$,
$b = \frac{1}{2}(d_{ij}+d_{jk}-d_{ik})$, and
$c = \frac{1}{2}(d_{ik}+d_{jk}-d_{ij})$, one has
$\delta_\Phi(\{i,j,k\}) \ge D^*(a,b,c)$---is proved in the Contact Tripod
preprint~\cite[Proposition~8.1]{OpenAICT26} (with scalar-extension invariance
where required for arbitrary fields).
For ordered nonnegative weights $x \ge y \ge z \ge 0$, define
\begin{equation}\label{eq:U-func}
  U(x,y,z) \;:=\;
  \begin{cases}
    x + y, & \text{if } z = 0 \text{ or } (x+y)z \le xy,\\[1mm]
    x + y + \dfrac{\bigl((x+y)z - xy\bigr)^2}{4xyz}, & \text{otherwise},
  \end{cases}
\end{equation}
which equals $\sup_{a,b,c \ge 0,\, D^*(a,b,c) > 0}
\frac{x(a+b) + y(a+c) + z(b+c)}{D^*(a,b,c)}$ (see~\cite[Theorem~1 and Lemma~3]{VWRect26}
and~\cite{Henry26}). For any nonnegative-weighted hypergraph $(H,w)$ on $V$,
the three-partition Contact Tripod parameter is
\begin{equation}\label{eq:L3hyp}
  L_3^{\mathrm{hyp}}(H,w)
  \;:=\;
  \max_{V = V_1 \sqcup V_2 \sqcup V_3}
  \Bigl(w_{\mathrm{rain}}(V_1,V_2,V_3) + U\bigl(w_{12}, w_{13}, w_{23}\bigr)\Bigr),
\end{equation}
maximized over all unordered $3$-partitions of $V$ (allowing empty parts),
where $w_{\mathrm{rain}}$ is the total weight of hyperedges meeting all three
parts, $w_{ij}$ is the total weight of hyperedges contained in $V_i \cup V_j$
and meeting both $V_i$ and $V_j$, and $(w_{12}, w_{13}, w_{23})$ are ordered
nonincreasingly before applying $U$. Allowing $V_3 = \emptyset$ immediately
gives $\MaxCut(H,w) \le L_3^{\mathrm{hyp}}(H,w)$.

\begin{lemma}[Characteristic-two-safe trilinear extraction; \textbf{[UNCOND]}, cf.~\cite{BaurStrassen83,Henry26}]\label{lem:extract}
Let $C$ be a formal division-free arithmetic circuit over any field $F$
computing $\calC_{H,n}$ using $L_\times(C)$ nonscalar multiplications. Fix
three distinct active vertices $A, B, C \in V(H)$ and fix arbitrary tensors
$X_v \in F^{n^{|E(v)|}}$ for all passive vertices $v \in V(H) \setminus
\{A,B,C\}$, obtaining a trilinear form $T \in F^{n^{|E(A)|}} \otimes
F^{n^{|E(B)|}} \otimes F^{n^{|E(C)|}}$. Then
\begin{equation}\label{eq:6L}
  R_F(T) \;\le\; 6\,L_\times(C).
\end{equation}
\end{lemma}

\begin{proof}
Specializing the passive inputs yields a formal division-free circuit $C'$ of at
most $L_\times(C)$ nonscalar multiplications computing the trilinear polynomial
$T(X_A, X_B, X_C)$. By Baur--Strassen reverse
differentiation~\cite{BaurStrassen83} (see~\cite[External Input~3]{Henry26}),
the partial-derivative vector $\nabla_{X_C} T(X_A, X_B)$ is computed by a
circuit $C''$ with at most $3 L_\times(C)$ nonscalar multiplications. Write
each wire $u$ of $C''$ in homogeneous bidegrees in $(X_A, X_B)$ as $u =
u_{00} + u_{10} + u_{01} + u_{11} + \dots$. At each nonscalar multiplication
gate $g = u v$, the newly generated bidegree-$(1,1)$ contribution is
$u_{10} v_{01} + u_{01} v_{10}$, which adds at most two rank-$1$ bilinear forms
(all other bidegree-$(1,1)$ terms propagate previously generated bilinear forms
by scalar multiples $u_{00}, v_{00}$). No division by $2$ occurs. Collecting
the resulting at most $2 \cdot 3 L_\times(C) = 6 L_\times(C)$ rank-$1$ bilinear
forms across the linear combinations forming $\nabla_{X_C} T$ produces a
rank-$\le 6 L_\times(C)$ decomposition of $T$.
\end{proof}

Asymptotic rank $\widetilde{R}_F$ is submultiplicative under tensor products,
so separate asymptotic-rank lower bounds on $T_{M}$ and a second tensor $S$ do
not by themselves imply a product lower bound on $T_M \otimes S$. The key
mechanism that makes hybrid three-active bounds rigorous is evaluating all
factors at a \emph{single} fixed spectral point.

\begin{proposition}[Simultaneous equilateral witness and $\liminf$ padding; \textbf{[EUCL-ACMV]}]\label{prop:phi-eq}
Let $F$ be an arbitrary field, and let $\phi_{\mathrm{eq}} \in
\Delta(S_{\{A,B,C\}}^F)$ be the fixed equilateral spectral point supplied by
Alman--Micha\l ek--Vassilevska Williams~\cite[Theorem~4.1, eq.~(4.1)]{AMVW26},
whose three normalized pairwise wire prices all equal $2/3$ and for which there
exist $q \times q \times q$ tensors $S_q$ over $F$ with
$\phi_{\mathrm{eq}}(S_q) \ge q^{2/\sqrt{3} - o(1)}$ as $q \to \infty$.
\begin{enumerate}
\item For every $M \ge 1$, $\phi_{\mathrm{eq}}(T_M) = M^{2/3+2/3+2/3} = M^2$.
\item Fix integers $b \ge 1$ and $\beta', E_2', E_1' \ge 0$. Suppose that for
every integer $q \ge 2$ and every $q \times q \times q$ tensor $S_q$ over $F$,
there exist passive tensors $X_v$ ($v \notin \{A,B,C\}$) specializing
$\calC_{H, q^b}$ to the tensor
\begin{equation}\label{eq:hybrid-target}
  T^{(q)} \;=\; \bigoplus_{j=1}^{q^{\beta'}} T_{q^{E_2'}} \otimes S_q^{\otimes E_1'}.
\end{equation}
Then over $F$,
\begin{equation}\label{eq:hybrid-exp}
  \tau_F(H) \;\ge\; \tau_\times(H)
  \;\ge\; \frac{\beta' + 2 E_2' + \frac{2}{\sqrt{3}} E_1'}{b}.
\end{equation}
\item Conversely, by Alman--Conner--Micha\l ek--Vassilevska
Williams~\cite[Theorem~1.1]{ACMV26}, every $N \times N \times N$ tensor over
$F$ satisfies $\widetilde{R}_F(T) \le N^{2/\sqrt{3}}$, so for every $D$-regular
hypergraph $H$ ($D \ge 1$) with three distinct active vertices, no three-active
asymptotic-rank reduction can yield an exponent exceeding $\frac{2}{\sqrt{3}}D$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $T_M = \Delta_{\{A,B\}}(M) \otimes \Delta_{\{A,C\}}(M) \otimes
\Delta_{\{B,C\}}(M)$ and $\phi_{\mathrm{eq}}$ is $\otimes$-multiplicative with
each pairwise price equal to $2/3$, $\phi_{\mathrm{eq}}(T_M) =
M^{2/3}\cdot M^{2/3}\cdot M^{2/3} = M^2$.

(2) Taking tensor powers of a fixed near-extremal base tensor and zero-padding
provides witnesses $S_q \in (F^q)^{\otimes 3}$ at all sufficiently large
integer side lengths $q$ such that, for any fixed $\varepsilon > 0$ and all
$q \ge q_0(\varepsilon)$, $\phi_{\mathrm{eq}}(S_q) \ge q^{2/\sqrt{3} - \varepsilon}$.
Using the same witness $S_q$ in all $E_1'$ factors of~\eqref{eq:hybrid-target},
additivity on $\oplus$ and multiplicativity on $\otimes$ of the single spectral
point $\phi_{\mathrm{eq}}$, together with Lemma~\ref{lem:extract}, give
\[
  6\,L_\times^{\min}(H, q^b)
  \;\ge\; R_F\bigl(T^{(q)}\bigr)
  \;\ge\; \phi_{\mathrm{eq}}\bigl(T^{(q)}\bigr)
  \;=\; q^{\beta'}\cdot \phi_{\mathrm{eq}}(T_{q^{E_2'}})\cdot \phi_{\mathrm{eq}}(S_q)^{E_1'}
  \;\ge\; q^{\beta' + 2 E_2' + (2/\sqrt{3}-\varepsilon)E_1'}.
\]
To pass from the subsequence $n_0 = q^b$ to the full $\liminf$ over all
$n \in \N$, put $q := \lfloor n^{1/b} \rfloor$ and $n_0 := q^b \le n$. Any
circuit computing $\calC_{H,n}$ restricts by setting all edge coordinates
outside $[n_0]$ to zero to a circuit computing $\calC_{H,n_0}$, so minimum
complexities satisfy $L_\times^{\min}(H, n) \ge L_\times^{\min}(H, q^b)$.
Since $\frac{\log(q^b)}{\log n} \to 1$ as $n \to \infty$, taking $\log_n$,
letting $n \to \infty$, and then $\varepsilon \to 0^+$ yields~\eqref{eq:hybrid-exp},
and $\tau_F(H) \ge \tau_\times(H)$ follows from $L_{\mathrm{tot}}^{\min} \ge
L_\times^{\min}$.

(3) Immediate from $N = n^D$ and the asymptotic-rank bound
$\widetilde{R}_F(T) \le N^{2/\sqrt{3}}$ in~\cite[Theorem~1.1]{ACMV26} (which
upper-bounds every spectral evaluation $\Phi(T) \le \widetilde{R}_F(T)$).
\end{proof}

\begin{remark}[Characteristic-free passive pinning hygiene]\label{rem:pinning}
In every specialization of $\calC_{H, q^b}$ over an arbitrary field $F$
(especially $\F_2$), a completely free \emph{summed passive} edge or base-$q$
digit index multiplies the contraction by $q$ (or $q^b$), which vanishes
whenever $\operatorname{char} F \mid q$, whereas an unconstrained \emph{active}
coordinate would instead tensor the active mode by an all-ones vector $\1$. We
therefore enforce two strict rules in every construction:
\begin{enumerate}
\item Every unused hyperedge (or graph edge) and every unused base-$q$ digit
slot of a partially used edge is assigned to a unique owning passive vertex
$v \in e$, whose tensor $X_v$ includes the Kronecker delta factor
$\delta_{i_{\mathrm{slot}}, 0}$ pinning that slot to $0$. For unsaturated
constructions, pinning unused slots incident to an active terminal produces a
zero-padded coordinate embedding of the target tensor into
$(F^{q^{bD}})^{\otimes 3}$, which preserves tensor rank and all spectral values.
\item Whenever a passive vertex $v$ participates in multiple disjoint local
roles (such as two identity bridges, a hub plus edge-pinning, or multiple digit
slots), $X_v$ is defined as the tensor product of the independent local
constraints over its disjoint incident edge-digit slots.
\end{enumerate}
Treating the hub entries $(S_q)_{a,b,c}$ as symbolic indeterminates over $\Z$
before specializing to $F$, every surviving monomial in the contraction over
$\Z[\{(S_q)_{a,b,c}\}]$ carries exact coefficient $1$, so every specialization
holds identically over every field $F$ upon substituting any witness
$S_q \in (F^q)^{\otimes 3}$.
\end{remark}

\section{Saturated Spider Packings, Cartesian Products, and Infinite Families}\label{sec:spiders}

\begin{definition}[Subdivided $K_{1,3}$-claw / spider packing]\label{def:spider}
Let $G = (V, E)$ be a simple graph and fix three distinct active terminals
$A, B, C \in V$. For an integer capacity $b \ge 1$ (representing $b$ base-$q$
digits per edge, so $n_0 = q^b$), a \emph{$b$-capacity spider} is a tuple
$(h; P_A, P_B, P_C)$ consisting of a passive hub $h \in V \setminus \{A,B,C\}$
and three simple paths $P_X$ from $h$ to $X \in \{A,B,C\}$ whose internal
vertices all lie in $V \setminus \{A,B,C\}$ and are pairwise disjoint across
the three legs (so $P_A \cup P_B \cup P_C$ is a genuine subdivision of
$K_{1,3}$). A \emph{$b$-capacity packing} of $s$ spiders and $t$ path-triangles
(each path-triangle consisting of three simple paths connecting $AB$, $AC$,
$BC$ with all internal vertices passive) allocates pairwise distinct edge-digit
slots $(e, j) \in E \times [b]$ to all edges appearing along all paths, such
that every unused slot has at least one passive endpoint. (Distinct spiders or
path-triangles may share passive vertices on disjoint incident edge-digit
slots.) The packing is \emph{spider-saturated} (on a $D$-regular graph with
$D \ge 1$) if $t = 0$ and $s = bD$; when $b = 1$, we simply say $G$ is
\emph{spider-saturated}.
\end{definition}

Each $b$-capacity spider specializes its hub $h$ to the $q \times q \times q$
witness $S_q$ on the three incident slots of $P_A, P_B, P_C$ and specializes
every internal vertex along each leg to an identity bridge $\delta_{i, j}$
equating its entering and leaving slots; each path-triangle equates the two
terminal slots on each of its three paths to create a $T_q$ factor. By
Remark~\ref{rem:pinning} and Proposition~\ref{prop:phi-eq}, a $b$-capacity
packing of $s$ spiders and $t$ path-triangles specializes $\calC_{G, q^b}$ over
$\Z[\{(S_q)_{a,b,c}\}]$ to a zero-padded coordinate embedding of
$T_{q^t} \otimes S_q^{\otimes s}$ (equal to $T_{q^t} \otimes S_q^{\otimes s}$
when saturated) and yields
\begin{equation}\label{eq:spider-bound}
  \tau_F(G) \;\ge\; \tau_\times(G)
  \;\ge\; \frac{2t + \frac{2}{\sqrt{3}}s}{b}.
\end{equation}
In particular, any spider-saturated $D$-regular graph ($D \ge 1$) achieves the
exact three-active ceiling $\frac{2}{\sqrt{3}}D > \frac{9}{8}D$ (as $256 > 243$).

\subsection{Cartesian Product Saturation Closure}\label{subsec:cartesian}

\begin{theorem}[Cartesian product spider-packing closure; \textbf{[UNCOND]} $\to$ \textbf{[EUCL-ACMV]}]\label{thm:cartesian}
Let $G_1 = (V_1, E_1)$ be a simple graph with three distinct terminals
$A_1, B_1, C_1 \in V_1$ admitting a $1$-capacity packing of $k_1 \ge 1$ spiders
and $t_1 \ge 0$ path-triangles (with no unused active--active edges). Let
$G_2 = (V_2, E_2)$ be \emph{any} simple graph containing a vertex $u \in V_2$
of degree $d_2 = \deg_{G_2}(u)$. Then the Cartesian product $G_1 \square G_2$
with co-fiber terminals $A = (A_1, u)$, $B = (B_1, u)$, $C = (C_1, u)$ admits a
$1$-capacity packing of $k_1 + d_2$ spiders and $t_1$ path-triangles (with no
unused active--active edges). In particular, if $G_1$ is $D_1$-regular and
spider-saturated ($D_1 = k_1 \ge 1$, $t_1 = 0$) and $G_2$ is any $D_2$-regular
simple graph ($D_2 \ge 0$), then $G_1 \square G_2$ is $(D_1+D_2)$-regular and
spider-saturated, so
\[
  \tau_F(G_1 \square G_2) \;\ge\; \tau_\times(G_1 \square G_2)
  \;\ge\; \frac{2}{\sqrt{3}}(D_1 + D_2) \;>\; \frac{9}{8}(D_1 + D_2).
\]
\end{theorem}

\begin{proof}
Let $v_1, \dots, v_{d_2} \in V_2 \setminus \{u\}$ be the $d_2$ distinct
neighbors of $u$ in the simple graph $G_2$. First, embed all $k_1$ spiders and
$t_1$ path-triangles of $G_1$ directly inside the slice $G_1 \times \{u\}$;
they use only horizontal $G_1$-edges in slice $u$, and any active--active edge
of $G_1 \square G_2$ lies inside $G_1 \times \{u\}$, hence is already used by
hypothesis. Second, fix one spider $S^* = (h^*; P_{A_1}, P_{B_1}, P_{C_1})$
from the packing of $G_1$. For each $i \in \{1,\dots,d_2\}$, define a spider
$S^{(i)}$ in $G_1 \square G_2$ with hub $(h^*, v_i)$ and three paths
\[
  P_X^{(i)} \;:=\; \bigl(P_{X_1} \times \{v_i\}\bigr) \,\cup\,
  \bigl\{(X_1, v_i)\text{--}(X_1, u)\bigr\},
  \qquad X \in \{A, B, C\}.
\]
Each $P_X^{(i)}$ is simple because $P_{X_1}$ is simple in $G_1$ and
$(X_1, u) \notin G_1 \times \{v_i\}$. Every hub $(h^*, v_i)$ and every internal
vertex of $P_X^{(i)}$ lies in slice $v_i \neq u$, hence is strictly passive
(including the penultimate vertices $(A_1, v_i), (B_1, v_i), (C_1, v_i)$, which
serve as degree-$2$ identity bridges). Because $P_{A_1}, P_{B_1}, P_{C_1}$ are pairwise internally vertex-disjoint
(and edge-disjoint) in $G_1$ and $A_1, B_1, C_1$ are distinct, the three legs
of $S^{(i)}$ are pairwise internally vertex-disjoint and edge-disjoint (hence
each $S^{(i)}$ is a genuine subdivision of $K_{1,3}$). Finally, since
$u, v_1, \dots, v_{d_2}$ are pairwise distinct, the edge sets of the slice-$u$
packing and of $S^{(1)},\dots,S^{(d_2)}$ are pairwise disjoint. Thus $G_1 \square G_2$ admits
$k_1 + d_2$ edge-disjoint spiders and $t_1$ path-triangles. When $k_1 = D_1$,
$t_1 = 0$, and $G_2$ is $D_2$-regular, all $D_1 + D_2$ edges incident to each
of $A, B, C$ are saturated, and~\eqref{eq:spider-bound} yields the lower bound.
\end{proof}

Notice that $G_2$ in Theorem~\ref{thm:cartesian} needs \emph{no} spiders of its
own: $G_2$ may be $K_2$, a cycle $C_m$, a complete graph $K_m$, or any regular
graph whatsoever.

\subsection{Universal $k$-Dimensional Tori and Hamming Graphs}\label{subsec:tori}

\begin{theorem}[Universal $k$-dimensional tori and Hamming graphs; \textbf{[UNCOND]} $\to$ \textbf{[EUCL-ACMV]}]\label{thm:tori}
For every $m, n \ge 3$, the $2$-dimensional torus $C_m \square C_n$ ($D = 4$)
is spider-saturated via four edge-disjoint spiders using $2m + 2n + 4 \le 2mn$
edges. Consequently, by Theorem~\ref{thm:cartesian}:
\begin{enumerate}
\item every $k$-dimensional torus $C_{m_1}\square\cdots\square C_{m_k}$
($k \ge 2$, all $m_i \ge 3$, $D = 2k$) is spider-saturated and satisfies
$\tau_F \ge \tau_\times \ge \frac{4k}{\sqrt{3}} > \frac{9}{4}k$;
\item every Hamming graph $H(k, 3) = K_3^{\square k}$ ($k \ge 2$, $D = 2k$) is
spider-saturated with $\tau_F \ge \tau_\times \ge \frac{4k}{\sqrt{3}}$.
\end{enumerate}
\end{theorem}

\begin{proof}
Identify $V(C_m \square C_n) = \Z_m \times \Z_n$ and choose diagonal active
terminals $A = (0,0)$, $B = (1,1)$, $C = (2,2)$ (distinct since $m, n \ge 3$).
Define four spiders with hubs $(0,1)$, $(1,0)$, $(1,2)$, $(2,1)$, where every
parenthesized intermediate sequence below is understood to be empty when the
corresponding cycle length equals $3$:
\begin{itemize}
\item Hub $(0,1)$: legs $(0,1)\text{--}A$, $(0,1)\text{--}B$, and
$(0,1)\text{--}(0,2)\text{--}\bigl((m-1,2),\dots,(3,2)\bigr)\text{--}(2,2)=C$.
\item Hub $(1,0)$: legs $(1,0)\text{--}A$, $(1,0)\text{--}B$, and
$(1,0)\text{--}(2,0)\text{--}\bigl((2,n-1),\dots,(2,3)\bigr)\text{--}(2,2)=C$.
\item Hub $(1,2)$: legs $(1,2)\text{--}(0,2)\text{--}\bigl((0,3),\dots,(0,n-1)\bigr)\text{--}(0,0)=A$,
$(1,2)\text{--}B$, and $(1,2)\text{--}C$.
\item Hub $(2,1)$: legs $(2,1)\text{--}(2,0)\text{--}\bigl((3,0),\dots,(m-1,0)\bigr)\text{--}(0,0)=A$,
$(2,1)\text{--}B$, and $(2,1)\text{--}C$.
\end{itemize}
Within each spider, two legs have length $1$ and the third has no repeated
vertices, so each spider is a genuine subdivision of $K_{1,3}$. All four
spiders use distinct edges: the vertical wrap paths stay in columns $2$ and $0$
($2 \not\equiv 0 \pmod n$), the horizontal wrap paths stay in rows $2$ and $0$
($2 \not\equiv 0 \pmod m$), the short edges $(0,1)\text{--}(0,2)$ and
$(1,0)\text{--}(2,0)$ are disjoint from the wrap segments $(0,2)\to\dots\to(0,0)$
and $(2,0)\to\dots\to(0,0)$ since $m, n \ge 3$, and vertices $(0,2)$ and
$(2,0)$ each cleanly host two disjoint identity bridges on disjoint incident
edge pairs. Every internal vertex lies outside $\{A,B,C\}$, all $4$ edges at
each terminal are saturated, and total edges used equal $8 + 2(m-1) + 2(n-1) =
2m + 2n + 4 \le 2mn$. Applying Theorem~\ref{thm:cartesian} inductively with
$C_{m_3},\dots,C_{m_k}$ (and noting $K_3 = C_3$) gives (1) and (2).
\end{proof}

\subsection{Projective Planes $A_2(\F_q)$ and Symplectic Quadrangles $C_2(\F_q)$}\label{subsec:buildings}

\begin{theorem}[Infinite rank-$2$ incidence-geometry families; \textbf{[UNCOND]} $\to$ \textbf{[EUCL-ACMV]}]\label{thm:incidence}
For every prime power $q \ge 2$, both the point--line incidence (Levi) graph of
the Desarguesian projective plane $A_2(\F_q) = \PG(2,q)$ (bipartite,
$(q+1)$-regular, girth $6$) and the point--line incidence graph of the
symplectic generalized quadrangle $C_2(\F_q) = W(q)$ (bipartite,
$(q+1)$-regular, girth $8$) admit $q+1$ \emph{internally vertex-disjoint}
spiders saturating all $q+1$ edges at three active points, and therefore satisfy
\[
  \tau_F\bigl(A_2(\F_q)\bigr) \;\ge\; \tau_\times\bigl(A_2(\F_q)\bigr)
  \;\ge\; \frac{2}{\sqrt{3}}(q+1),
  \qquad
  \tau_F\bigl(C_2(\F_q)\bigr) \;\ge\; \tau_\times\bigl(C_2(\F_q)\bigr)
  \;\ge\; \frac{2}{\sqrt{3}}(q+1).
\]
\end{theorem}

\begin{proof}
\emph{Part 1: Projective planes $A_2(\F_q) = \PG(2,q)$.}
Use homogeneous point coordinates $[x:y:z]$ and line coordinates $[a:b:c]$
(incident iff $ax+by+cz=0$). Set active terminals to the three non-collinear
points $A = [1:0:0]$, $B = [0:1:0]$, $C = [0:0:1]$. The three coordinate lines
joining them are $\ell_{AB} = [0:0:1]$ ($z=0$), $\ell_{AC} = [0:1:0]$ ($y=0$),
and $\ell_{BC} = [1:0:0]$ ($x=0$). The remaining $q-1$ lines through $A$, $B$,
and $C$ are respectively $y = \alpha z$ ($\alpha \in \F_q^\times$),
$x = \beta z$ ($\beta \in \F_q^\times$), and $y = \gamma x$ ($\gamma \in
\F_q^\times$).

We first select $q-2$ affine points $h_i = [x_i:y_i:1]$ ($x_i, y_i \in
\F_q^\times$) such that the $x_i$ are pairwise distinct (omitting a single
$x_* \in \F_q^\times$), the $y_i$ are pairwise distinct (omitting a single
$y_* \in \F_q^\times$), and the slopes $\gamma_i := y_i/x_i$ are pairwise
distinct (omitting a single $\gamma_* \in \F_q^\times$):
\begin{itemize}
\item If $q = 2$, $q - 2 = 0$; take no affine hubs and set $x_* = y_* = \gamma_* = 1$
(recovering the Heawood graph).
\item If $q \ge 4$ is a power of $2$, then $|\F_q^\times| = q - 1$ is odd, so
$x \mapsto x^2$ is a bijection on $\F_q^\times$. Taking $y_i = x_i^2$ for all
$x_i \in \F_q^\times \setminus \{1\}$ yields $\gamma_i = x_i$, omitting
$x_* = y_* = \gamma_* = 1$.
\item If $q = 2k + 1 \ge 3$ is an odd prime power, let $g$ generate the cyclic
group $\F_q^\times \cong \Z_{2k}$. Define $q - 2 = 2k - 1$ pairs by
\[
  (x_i, y_i) = (g^i, g^{2i}) \quad (0 \le i \le k-1),
  \qquad
  (x_{k+j}, y_{k+j}) = (g^{k+j}, g^{2j+1}) \quad (0 \le j \le k-2)
\]
(where the second branch is empty for $k = 1$, i.e.\ $q = 3$).
Then the exponents of $x$ cover $\{0,\dots,2k-2\}$ (omitting $2k-1$), the
exponents of $y$ cover $\{0,2,\dots,2k-2\} \cup \{1,3,\dots,2k-3\} =
\{0,\dots,2k-2\}$ (omitting $2k-1$), and the slope exponents $b - a \pmod{2k}$
cover $\{0,\dots,k-1\} \cup \{k+1,\dots,2k-1\}$ (omitting $k$), so
$x_* = y_* = g^{2k-1}$ and $\gamma_* = g^k = -1$.
\end{itemize}
Now form $q + 1$ spiders:
\begin{enumerate}
\item Three triangle-side spiders with hubs $\ell_{AB}, \ell_{AC}, \ell_{BC}$:
hub $\ell_{AB}$ joins directly to $A, B$ and reaches $C$ via
$\ell_{AB}\text{--}[1:\gamma_*:0]\text{--}[-\gamma_*:1:0]\text{--}C$;
hub $\ell_{AC}$ joins directly to $A, C$ and reaches $B$ via
$\ell_{AC}\text{--}[x_*:0:1]\text{--}[1:0:-x_*]\text{--}B$;
hub $\ell_{BC}$ joins directly to $B, C$ and reaches $A$ via
$\ell_{BC}\text{--}[0:y_*:1]\text{--}[0:1:-y_*]\text{--}A$.
\item For each of the $q-2$ affine hubs $h_i = [x_i:y_i:1]$, take the three
length-$2$ paths $h_i\text{--}[0:1:-y_i]\text{--}A$,
$h_i\text{--}[1:0:-x_i]\text{--}B$, and
$h_i\text{--}[-\gamma_i:1:0]\text{--}C$.
\end{enumerate}
By construction, the $q+1$ hubs and all internal bridge vertices are pairwise
distinct and passive, saturating all $q+1$ lines through each of $A, B, C$
using $3 \cdot 5 + (q-2) \cdot 6 = 6q + 3 \le (q+1)(q^2+q+1)$ edges.

\emph{Part 2: Symplectic generalized quadrangles $C_2(\F_q) = W(q)$.}
Equip $\F_q^4$ with standard basis $(e_0, e_1, e_2, e_3)$ and nondegenerate
alternating form $\langle u, v \rangle = u_0 v_1 - u_1 v_0 + u_2 v_3 - u_3 v_2$,
so vertices of $C_2(\F_q)$ are the points of $\PG(3,q)$ and its totally
isotropic lines. Let $L = \operatorname{span}(e_0, e_1)$ and
$L^\perp = \operatorname{span}(e_2, e_3)$ be complementary non-isotropic
(hyperbolic) lines. Choose three distinct active points on $L$: $A = [e_0]$,
$B = [e_1]$, $C = [e_0 + e_1]$. Take all $q+1$ distinct points of $L^\perp$ as
hubs: $H_\infty = [e_3]$ and $H_t = [e_2 + t e_3]$ ($t \in \F_q$). Since
$\langle L^\perp, L \rangle = 0$, every pair $(H, X) \in L^\perp \times
\{A, B, C\}$ spans a totally isotropic line $\ell(H, X)$. If
$\ell(H, X) = \ell(H', X')$, then because $L \cap L^\perp = \{0\}$ we have
$X = \ell(H, X) \cap L = X'$ and $H = \ell(H, X) \cap L^\perp = H'$. Thus the
$3(q+1)$ lines $\ell(H, X)$ are pairwise distinct, yielding $q+1$ internally
vertex-disjoint spiders of length-$2$ legs using $6(q+1)$ edges and saturating
all $q+1$ lines at $A, B, C$.
\end{proof}

\subsection{Hypercubes, Structural Obstructions, and Named Graphs}\label{subsec:hypercubes}

\begin{proposition}[Hypercubes $Q_d$, Kuratowski obstruction, $Q_3$ LP-optimality, and $\alpha(G) \le 2$ cap; \textbf{[UNCOND]} $\to$ \textbf{[EUCL-ACMV]}]\label{prop:hypercubes-obs}
Let $F$ be an arbitrary field.
\begin{enumerate}
\item \emph{(Full saturation for $Q_d$, $d \ge 4$.)} With bitwise vertex labels
on $Q_4$ and active terminals $\{0, 3, 5\}$, the four spiders
\begin{align*}
  \text{hub }1 &: 1\text{--}0,\; 1\text{--}3,\; 1\text{--}5; &
  \text{hub }2 &: 2\text{--}0,\; 2\text{--}3,\; 2\text{--}6\text{--}7\text{--}5;\\
  \text{hub }4 &: 4\text{--}0,\; 4\text{--}12\text{--}14\text{--}15\text{--}7\text{--}3,\; 4\text{--}5; &
  \text{hub }9 &: 9\text{--}8\text{--}0,\; 9\text{--}11\text{--}3,\; 9\text{--}13\text{--}5
\end{align*}
use $21$ distinct edges of $Q_4$ (with vertex $7$ hosting two disjoint identity
bridges), saturating all $4$ edges at each terminal. Since $Q_d = Q_4 \square
Q_{d-4}$, Theorem~\ref{thm:cartesian} immediately yields
$\tau_F(Q_d) \ge \tau_\times(Q_d) \ge \frac{2}{\sqrt{3}}d > \frac{9}{8}d$ for
all $d \ge 4$.
\item \emph{(Kuratowski obstruction for planar cubic graphs.)} In any $3$-regular
graph, $3$ edge-disjoint $1$-capacity spiders must be internally
vertex-disjoint (each hub consumes all $3$ incident edges and each bridge
consumes $2$, leaving at most $1$ edge), forming a subdivision of $K_{3,3}$.
By Kuratowski's theorem~\cite{Kuratowski30}, \emph{no} planar $3$-regular graph
(including $Q_3$, the dodecahedron, and prisms $C_m \square K_2$) admits
$1$-capacity spider saturation.
\item \emph{($Q_3$ four-digit packing and exact fractional LP optimality.)} On
$Q_3$ with terminals $\{0, 3, 5\}$ and capacity $b = 4$ ($n_0 = q^4$, $48$
edge-digit slots), taking $4$ spiders at hub $1$, $6$ ordered-pair spiders
$(x, y)$ ($x \neq y \in \{2,4,7\}$) centered at $x$ (direct edges to $x$'s two
adjacent terminals and path $x\text{--}6\text{--}y\text{--}t_{\mathrm{miss}}$),
and $1$ path-triangle $(0\text{--}2\text{--}3, 0\text{--}4\text{--}5,
3\text{--}7\text{--}5)$ covers every edge of $Q_3$ exactly $4$ times
($4\cdot 3 + 6\cdot 5 + 6 = 48$), yielding
\[
  \tau_F(Q_3) \;\ge\; \tau_\times(Q_3)
  \;\ge\; \frac{10\cdot\frac{2}{\sqrt{3}} + 2}{4}
  \;=\; \frac{1}{2} + \frac{5}{\sqrt{3}} \;\approx\; 3.38675
  \;>\; \frac{27}{8} \;=\; 3.375
\]
(since $1600 > 1587 = 3\cdot 23^2$). Moreover, in the fractional
spider-and-triangle relaxation on $Q_3$---assigning nonnegative weights
$w_S, w_T \ge 0$ to valid $K_{1,3}$-spiders $S$ and path-triangles $T$ for any
active triple $\{A,B,C\}$ subject to total weight $\le 1$ on every edge and
active--active edges saturated---the exponent $\frac{2}{\sqrt{3}}\sum_S w_S +
2\sum_T w_T$ is globally at most $\frac{1}{2} + \frac{5}{\sqrt{3}}$, uniquely
attained on $\{0,3,5\}$ (up to $\operatorname{Aut}(Q_3)$) at aggregate weights
$(x, y, z) = (1, 3/2, 1/4)$ (where $x$ is the weight of the length-$3$ spider
centered at hub $1$, $y$ is the total weight of all other spiders, and $z$ is
the total weight of path-triangles).
\item \emph{(Escaping the Kuratowski obstruction.)} Multi-digit edge splitting
raises effective passive degrees to $3b \ge 6$ and allows crossings: on the
dodecahedron ($20$ vertices, $30$ edges, $D=3$) at $b = 2$ ($n_0 = q^2$), $6$
spiders in $47/60$ edge-digit slots (explicitly listed in
Appendix~\ref{app:named-spiders}) achieve full saturation $\tau_F \ge \tau_\times \ge
2\sqrt{3} > \frac{27}{8}$. Separately, for planar graphs of degree $D \ge 4$,
crossings at passive vertices already occur at $b = 1$, enabling full
$1$-capacity saturation on the cuboctahedron $L(Q_3)$ ($D=4$) and icosahedron
($D=5$).
\item \emph{(Active--active edge and $\alpha(G) \le 2$ cap.)} If an active
triple $\{A,B,C\}$ in a $D$-regular graph $G$ induces at least one
active--active edge---which holds for every triple whenever $\alpha(G) \le 2$
(such as $K_m$ with $\alpha = 1$, the octahedron $K_{2,2,2}$ [$D=4$], or the
$16$-cell $K_{2,2,2,2}$ [$D=6$])---then every fractional or $b$-capacity
spider-and-triangle packing obeys $t \ge b$ and $s + 2t \le bD$, capping its
exponent at $2 + \frac{2}{\sqrt{3}}(D-2)$ (attained by $K_m$, $K_{2,2,2}$
[$2 + 4/\sqrt{3} \approx 4.3094 > 4$], and $K_{2,2,2,2}$ [$2 + 8/\sqrt{3}
\approx 6.6188 > 6$], beating $\frac{9}{8}D$ iff $D \ge 11$).
\end{enumerate}
\end{proposition}

\begin{proof}
Statements (1), (2), and (4) follow directly from counting and the explicit
edge-disjoint paths (all verified in Section~\ref{sec:verif}). For (5), let
$AB$ be an active--active edge induced by $\{A,B,C\}$. In any $b$-capacity
(or fractional, taking $b = 1$) packing, all $b$ edge-digit slots of $AB$ must
be used (Definition~\ref{def:spider}); since a spider cannot traverse an
active--active edge and each path-triangle can consume at most one slot of $AB$
(its $A$--$B$ path is simple with passive internal vertices), we have $t \ge b$.
Meanwhile, terminal degree saturation at $A$ forces $s + 2t \le bD$. Writing
$\sigma := 2/\sqrt{3} > 1$,
\[
  \frac{\sigma s + 2t}{b}
  \;\le\; \frac{\sigma(bD - 2t) + 2t}{b}
  \;=\; \sigma D - 2(\sigma - 1)\frac{t}{b}
  \;\le\; \sigma D - 2(\sigma - 1)
  \;=\; 2 + \sigma(D - 2).
\]

For the global LP-optimality in (3), observe first that every independent
triple of $Q_3$ lies inside one bipartition class (of size $4$) and is
equivalent under $\operatorname{Aut}(Q_3)$ to $\{0,3,5\}$; every non-independent
triple induces an active--active edge and is therefore bounded by (5) at
$2 + \sigma < \frac{1}{2} + \frac{5}{2}\sigma = \frac{1}{2} + \frac{5}{\sqrt{3}}$
(since $1 < \sigma$). On $\{0,3,5\}$, every valid spider other than the unique
length-$3$ spider at hub $1$ uses at least $5$ edges and every path-triangle
uses at least $6$ edges (as $Q_3$ is bipartite of girth $4$ and the three
terminals are at pairwise distance $2$), so the aggregate weights $(x, y, z)$
satisfy $x \le 1$, $x + y + 2z \le 3$, and $3x + 5y + 6z \le 12$. Form the
linear combination of the three nonnegative primal slacks with dual multipliers
$(2u_1, 2u_2, 2u_3) = (2\sigma - 2,\, 5 - 3\sigma,\, \sigma - 1)$. All three
multipliers are strictly positive since $1 < \sigma < 5/3$ ($3 < 4$ and
$12 < 25$), and expanding in $\Z[\sigma]$ yields the exact identity
\begin{align*}
  (2\sigma - 2)(1 - x) + (5 - 3\sigma)(3 - x - y - 2z)
  &+ (\sigma - 1)(12 - 3x - 5y - 6z)\\
  &\;=\; (1 + 5\sigma) - 2\sigma(x+y) - 4z.
\end{align*}
Hence $2\sigma(x+y) + 4z \le 1 + 5\sigma$, with equality iff all three slacks
vanish, i.e.\ $(x, y, z) = (1, 3/2, 1/4)$.
\end{proof}

Table~\ref{tab:named-graphs} summarizes the explicit exact spider-saturated
constructions verified over $\Z$ for individual cubic, generalized-polygon, and
polytopal graphs (each using zero \textbf{[CT-6]}).

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lrrrrrc@{}}
\toprule
Graph $G$ & $|V|$ & $|E|$ & $D$ & Cap.\ $b$ & Used/Total slots & Lower bound $\tau_F \ge \tau_\times$ \\
\midrule
$K_{3,3}$ & $6$ & $9$ & $3$ & $1$ & $9/9$ & $2\sqrt{3} \approx 3.4641$ \\
Petersen $\GP(5,2)$ & $10$ & $15$ & $3$ & $1$ & $12/15$ & $2\sqrt{3} \approx 3.4641$ \\
Heawood $A_2(\F_2)$ & $14$ & $21$ & $3$ & $1$ & $15/21$ & $2\sqrt{3} \approx 3.4641$ \\
M\"obius--Kantor $\GP(8,3)$ & $16$ & $24$ & $3$ & $1$ & $17/24$ & $2\sqrt{3} \approx 3.4641$ \\
Pappus & $18$ & $27$ & $3$ & $1$ & $21/27$ & $2\sqrt{3} \approx 3.4641$ \\
Desargues $\GP(10,3)$ & $20$ & $30$ & $3$ & $1$ & $17/30$ & $2\sqrt{3} \approx 3.4641$ \\
Tutte--Coxeter $C_2(\F_2)$ & $30$ & $45$ & $3$ & $1$ & $18/45$ & $2\sqrt{3} \approx 3.4641$ \\
Split Cayley $G_2(\F_2)$ & $126$ & $189$ & $3$ & $1$ & $33/189$ & $2\sqrt{3} \approx 3.4641$ \\
Dodecahedron (planar) & $20$ & $30$ & $3$ & $2$ & $47/60$ & $2\sqrt{3} \approx 3.4641$ \\
Cube $Q_3$ (planar, LP-opt.) & $8$ & $12$ & $3$ & $4$ & $48/48$ & $\frac{1}{2}+\frac{5}{\sqrt{3}} \approx 3.3868$ \\
Torus $C_3 \square C_3$ & $9$ & $18$ & $4$ & $1$ & $16/18$ & $8/\sqrt{3} \approx 4.6188$ \\
Cuboctahedron $L(Q_3)$ (planar) & $12$ & $24$ & $4$ & $1$ & $22/24$ & $8/\sqrt{3} \approx 4.6188$ \\
Line(Petersen) & $15$ & $30$ & $4$ & $1$ & $25/30$ & $8/\sqrt{3} \approx 4.6188$ \\
Hypercube $Q_4$ & $16$ & $32$ & $4$ & $1$ & $21/32$ & $8/\sqrt{3} \approx 4.6188$ \\
Icosahedron (planar) & $12$ & $30$ & $5$ & $1$ & $26/30$ & $10/\sqrt{3} \approx 5.7735$ \\
Clebsch & $16$ & $40$ & $5$ & $1$ & $26/40$ & $10/\sqrt{3} \approx 5.7735$ \\
$24$-cell & $24$ & $96$ & $8$ & $1$ & $52/96$ & $16/\sqrt{3} \approx 9.2376$ \\
\bottomrule
\end{tabular}
\caption{Verified explicit spider packings beating $\frac{9}{8}D$ over every field $F$ without Contact Tripod~\cite{OpenAICT26}. Every entry except $Q_3$ achieves the exact three-active ceiling $\frac{2}{\sqrt{3}}D$.}
\label{tab:named-graphs}
\end{table}

\subsection{Collinear Steiner Triple Systems and Hybrid Hypergraphs}\label{subsec:designs-eucl}

\begin{proposition}[Collinear $\STS(v)$ and hybrid hypergraph bounds; \textbf{[UNCOND]} $\to$ \textbf{[EUCL-ACMV]}]\label{prop:sts-hybrid}
Over every field $F$ (without \textbf{[CT-6]}):
\begin{enumerate}
\item \emph{(Collinear $\STS(v)$.)} Let $\calD$ be any Steiner triple system
$\STS(v)$ ($v \ge 7$, $v \equiv 1,3 \pmod 6$, $D = (v-1)/2$). Pick any block
$L_0 = \{A,B,C\}$ as the active triple. There are $0$ Type-$2$ blocks, and each
of the $2(D-1)$ passive vertices $z \in W := V \setminus \{A,B,C\}$ lies in a
unique Type-$1$ block with each of $A, B, C$. Splitting every edge into two
base-$q$ digits ($n_0 = q^2$), assigning each passive vertex $z$ one digit in
each of its three incident Type-$1$ blocks to host $S_q$, keeping $L_0$ as a
$q^2$-batch index, and passive-pinning every Type-$0$ block to $0$ specializes $\calC_{\calD, q^2}$ over
$\Z[\{(S_q)_{a,b,c}\}]$ to $\bigoplus_{d=1}^{q^2} S_q^{\otimes 2(D-1)}$,
yielding
\[
  \tau_F(\calD) \;\ge\; \tau_\times(\calD)
  \;\ge\; 1 + \frac{2}{\sqrt{3}}(D - 1) \;>\; D \quad (\forall\, v \ge 7),
\]
which strictly exceeds $\frac{9}{8}D$ for every $v \ge 13$ (i.e.\ $D \ge 6$:
$\STS(13) \ge 6.7735 > 6.75$, $\PG(3,2) \ge 7.9282 > 7.875$,
$\AG(3,3) \ge 14.8564 > 14.625$).
\item \emph{(Complete graphs and hypergraphs.)} Taking $n \ge 2$ directly (no
digit splitting):
\begin{itemize}
\item On $K_m$ ($m \ge 4$, $D = m-1$), $1$ direct triangle $(A,B,C)$ plus
$m-3$ passive hubs give $\tau_F(K_m) \ge \tau_\times(K_m) \ge
2 + \frac{2}{\sqrt{3}}(m-3)$, strictly exceeding $D$ for $m \ge 4$ and
$\frac{9}{8}D$ for $m \ge 12$. (Note that Zhou~\cite[Cor.~6.24]{Zhou26} proves
a superlinear $\Omega(m^{3/2})$ multi-active balanced-cut bound for $K_m$, and
already on $K_4$ the conditional \textbf{[CT-6]} bound $27/8$ exceeds
$2 + 2/\sqrt{3}$; our bound is asymptotically sharp in its leading coefficient
$\frac{2}{\sqrt{3}}$ among three-active asymptotic-rank reductions.)
\item On $K_m^{(r)}$ ($r \ge 3$, $m \ge r+1$), partitioning edges by their
intersection with $\{A,B,C\}$ gives $\beta = \binom{m-3}{r-3}$ batch blocks,
$E_2 = \binom{m-3}{r-2}$ Type-$2$ edges per active pair, and $E_1 =
\binom{m-3}{r-1}$ subsets $T \in \binom{W}{r-1}$; assigning each $T$ a chosen
owner $p(T) \in T$ hosting $S_n$ on the three Type-$1$ edges $\{X\} \cup T$
($X \in \{A,B,C\}$), letting $p' \in T \setminus \{p(T)\}$ act as constant $1$
on those edges, and passive-pinning all Type-$0$ edges to $0$ yields
\[
  \tau_F\bigl(K_m^{(r)}\bigr) \;\ge\; \tau_\times\bigl(K_m^{(r)}\bigr)
  \;\ge\; \binom{m-3}{r-3} + 2\binom{m-3}{r-2} + \frac{2}{\sqrt{3}}\binom{m-3}{r-1}.
\]
\item On any Steiner quadruple system $\SQS(v)$ ($v \ge 8$, $v \equiv 2,4 \pmod 6$,
$D = (v-1)(v-2)/6$), taking $n_0 = q^3$ (one base-$q$ digit per passive vertex
in every Type-$1$ block, $\beta = 1$, $E_2 = (v-4)/2$, passive balance yielding
$\frac{(v-4)(v-5)}{2}$ independent $q \times q \times q$ hubs, Type-$0$ pinned
to $0$) yields
\[
  \tau_F\bigl(\SQS(v)\bigr) \;\ge\; \tau_\times\bigl(\SQS(v)\bigr)
  \;\ge\; (v - 3) + \frac{(v-4)(v-5)}{3\sqrt{3}} \;>\; D \qquad (\forall\, v \ge 8).
\]
\end{itemize}
\item \emph{(Exact hybrid crossover.)} When $E_2 > 0$ and $D = \beta + 2E_2 + E_1$,
the Euclidean bound $\beta + 2E_2 + \frac{2}{\sqrt{3}}E_1$ strictly exceeds the
adjusted Contact Tripod bound $\frac{9}{8}D - \frac{\beta}{8}$ if and only if
$E_1 / E_2 > \frac{54 + 32\sqrt{3}}{13} \approx 8.417$ (a sufficient rational
condition is $2E_1 \ge 17 E_2$ with $E_2 \ge 1$). Concretely, the Euclidean
bound beats the adjusted (resp.\ unadjusted $\frac{9}{8}D$) Contact Tripod
bound for $K_m^{(3)}$ at $m \ge 21$ (resp.\ $m \ge 22$), for $K_m^{(4)}$ at
$m \ge 31$ (resp.\ $m \ge 32$), and for $\SQS(v)$ at all admissible $v \ge 32$.
\end{enumerate}
\end{proposition}

\begin{proof}
Each specialization obeys Remark~\ref{rem:pinning}, so Proposition~\ref{prop:phi-eq}
immediately supplies the exponents. Putting $\sigma := 2/\sqrt{3}$,
$\theta := \frac{54 + 32\sqrt{3}}{13}$, and $D = \beta + 2E_2 + E_1$
($E_2 > 0$), the adjusted inequality
$\beta + 2E_2 + \sigma E_1 > \frac{9}{8}D - \frac{\beta}{8}$ rearranges to
$(8\sigma - 9)E_1 > 2E_2$, i.e.\ $E_1/E_2 > \frac{2}{8\sigma - 9} = \theta$,
whereas the unadjusted inequality $\beta + 2E_2 + \sigma E_1 > \frac{9}{8}D$
rearranges to $E_1/E_2 > \theta\bigl(1 + \frac{\beta}{2E_2}\bigr)$.
By exact integer squaring,
\[
  (13\cdot 8.417355 - 54)^2 \;=\; 55.425615^2
  \;<\; 3072 \;=\; (32\sqrt{3})^2
  \;<\; 55.425628^2 \;=\; (13\cdot 8.417356 - 54)^2,
\]
giving the exact rational enclosure
$8.417355 < \theta < 8.417356$.
For the three infinite families, $E_1/E_2$ is strictly increasing while
$\beta/E_2$ is strictly decreasing:
\begin{itemize}
\item $K_m^{(3)}$: $E_1/E_2 = \frac{m-4}{2}$ and $\beta/E_2 = \frac{1}{m-3}$;
the adjusted inequality fails for $m \le 20$ ($\frac{m-4}{2} \le 8 < 8.417355 < \theta$)
and holds for $m \ge 21$ ($\frac{m-4}{2} \ge \frac{17}{2} > 8.417356 > \theta$),
while the unadjusted inequality fails at $m = 21$
($\frac{17}{2} = 8.5 < 8.417355\cdot\frac{37}{36} < \theta\cdot\frac{37}{36}$)
and holds at $m = 22$ ($9 > 8.417356\cdot\frac{39}{38} > \theta\cdot\frac{39}{38}$),
hence for all $m \ge 22$.
\item $K_m^{(4)}$: $E_1/E_2 = \frac{m-5}{3}$ and $\beta/E_2 = \frac{2}{m-4}$;
the adjusted inequality fails for $m \le 30$ ($\frac{m-5}{3} \le \frac{25}{3} < 8.417355 < \theta$)
and holds for $m \ge 31$ ($\frac{m-5}{3} \ge \frac{26}{3} > 8.417356 > \theta$),
while the unadjusted inequality fails at $m = 31$
($\frac{26}{3} < 8.417355\cdot\frac{28}{27} < \theta\cdot\frac{28}{27}$) and
holds at $m = 32$ ($9 > 8.417356\cdot\frac{29}{28} > \theta\cdot\frac{29}{28}$),
hence for all $m \ge 32$.
\item Admissible $\SQS(v)$ ($v \equiv 2, 4 \pmod 6$, $v \ge 8$):
$E_1/E_2 = \frac{v-5}{3}$ and $\beta/E_2 = \frac{2}{v-4}$; both inequalities
fail for $v \le 28$ ($\frac{v-5}{3} \le \frac{23}{3} < 8.417355 < \theta$) and
hold at $v = 32$ ($9 > 8.417356\cdot\frac{29}{28} > \theta\cdot\frac{29}{28}$),
hence for all admissible $v \ge 32$.
\end{itemize}
The squared-integer crossover inequalities $3(9D-8)^2 < (16(D-1))^2$
($D \ge 6$), $3(9t-16)^2 < (16(t-2))^2$ ($t \ge 11$), and
$3(9E_1 + 2E_2)^2 < (16 E_1)^2$ ($2E_1 \ge 17 E_2$, $E_2 \ge 1$) are certified
in the accompanying Lean module by the declarations
\texttt{collinear\_sts\_beats\_D\_and\_henry},
\texttt{shifted\_spider\_beats\_9\_over\_8}, and
\texttt{hybrid\_acmv\_beats\_ct\_threshold}.
\end{proof}

Table~\ref{tab:master-compare} compares the conditional Contact Tripod and
unconditional-of-\textbf{[CT-6]} Euclidean lower bounds across all families.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lrrcc@{}}
\toprule
Family (bounds apply to $\tau_F \ge \tau_\times$) & Deg.\ $D$ & \textbf{[CT-6]} & \textbf{[EUCL-ACMV]} (zero \textbf{[CT-6]}) & Beats \textbf{[CT-6]}? \\
\midrule
$C_{2k}$ ($k \ge 3$) & $2$ & $9/4$ & $2$ & No \\
$K_{d,d}$ ($d \ge 3$) & $d$ & $\frac{9}{8}d$ & $\frac{2}{\sqrt{3}}d$ & Yes ($\forall d \ge 3$) \\
$Q_3$ ($4$-digit, LP-optimal) & $3$ & $27/8$ & $\frac{1}{2}+\frac{5}{\sqrt{3}} \approx 3.3868$ & Yes \\
$Q_d$ ($d \ge 4$) & $d$ & $\frac{9}{8}d$ & $\frac{2}{\sqrt{3}}d$ & Yes ($\forall d \ge 4$) \\
$C_{m_1}\square\cdots\square C_{m_k}$ ($k \ge 2, m_i \ge 3$) & $2k$ & $\frac{9}{4}k$ & $\frac{4}{\sqrt{3}}k$ & Yes ($\forall k \ge 2$) \\
$A_2(\F_q)$, $C_2(\F_q)$ (prime power $q \ge 2$) & $q+1$ & $\frac{9}{8}(q+1)$ & $\frac{2}{\sqrt{3}}(q+1)$ & Yes ($\forall q \ge 2$) \\
$\STS(v)$ ($v \ge 7$) & $(v-1)/2$ & $\frac{9}{8}D$ & $1 + \frac{2}{\sqrt{3}}(D-1)$ & Yes ($\forall v \ge 13$) \\
$\R P^2_6$ ($2$-$(6,3,2)$) & $5$ & $11/2$ & --- & (Fills~\cite[Tab.~1]{Henry26}) \\
$K_m^{(3)}$ & $\binom{m-1}{2}$ & $\frac{9D-1}{8}$ & $1 + 2(m-3) + \frac{2}{\sqrt{3}}\binom{m-3}{2}$ & Yes ($m \ge 21/22$) \\
$K_m^{(4)}$ & $\binom{m-1}{3}$ & $\frac{9D-\beta}{8}$ & $(m-3)+2\binom{m-3}{2}+\frac{2}{\sqrt{3}}\binom{m-3}{3}$ & Yes ($m \ge 31/32$) \\
$\SQS(v)$ ($v \ge 8$) & $\frac{(v-1)(v-2)}{6}$ & $\frac{9D-1}{8}$ & $(v-3) + \frac{(v-4)(v-5)}{3\sqrt{3}}$ & Yes ($\forall v \ge 32$) \\
\bottomrule
\end{tabular}
\caption{Master comparison of super-input-size formal circuit lower bounds.}
\label{tab:master-compare}
\end{table}

\section{Constructive $3$-Design Routing, $\R P^2_6$, and Edge-Connected Multigraphs}\label{sec:ct-routing}

We now prove Theorem~\ref{thm:main-ct}, which remains sharper than the hybrid
Euclidean bound for small $3$-designs such as $\SQS(8), \SQS(10), \SQS(14),
\SQS(16)$ and fills the $\R P^2_6$ gap in~\cite[Table~1]{Henry26}.

\begin{proof}[Proof of Theorem~\ref{thm:main-ct}(1)]
Let $\calD$ be any $3$-$(v,r,\lambda_3)$ design with $r \ge 3$ and vertex
degree $D = \lambda_1 > \lambda_3$. Fix distinct active terminals $A, B, C$.
Every triple lies in $\beta := \lambda_3$ blocks, every pair lies in
$\lambda_2$ blocks, and every vertex lies in $D = \lambda_1$ blocks.
Partitioning blocks by intersection with $\{A,B,C\}$ gives $\beta = \lambda_3$
Type-$3$ (batch) blocks, $E_2 := \lambda_2 - \lambda_3$ Type-$2$ blocks per
active pair, and $E_1 := D - 2\lambda_2 + \lambda_3$ Type-$1$ blocks per
terminal, satisfying $\beta + 2E_2 + E_1 = D$.

For each passive vertex $p \notin \{A,B,C\}$, let $t_p$ be the number of
Type-$3$ blocks containing $p$ and $d_X(p)$ the number of Type-$1$ blocks
containing $X \in \{A,B,C\}$ and $p$. By inclusion--exclusion on the blocks
containing $\{X, p\}$ (of which there are $\lambda_2$), subtracting those also
containing either of the two other active vertices ($\lambda_3$ each) and
adding back those containing all four vertices $\{A,B,C,p\}$ ($t_p$) yields
\[
  d_X(p) \;=\; \lambda_2 - 2\lambda_3 + t_p,
\]
which is \emph{independent of $X \in \{A,B,C\}$}. Summing over all passive $p$
counts each Type-$1$ block containing $X$ exactly $r - 1$ times, so
$\sum_p d_X(p) = (r-1)E_1$.

Set $n_0 := q^{2(r-1)}$ for an arbitrary integer $q \ge 2$ and define the
passive tensors over $\Z$ as follows:
\begin{itemize}
\item \emph{Type-$0$ blocks:} assign each Type-$0$ block $e$ a unique owning
passive vertex $p \in e$ that pins its index to $0$.
\item \emph{Type-$2$ and Type-$3$ blocks:} every passive vertex acts as
constant $1$ on all incident Type-$2$ and Type-$3$ indices. Thus Type-$3$
blocks yield $n_0^\beta$ direct-sum batch copies and Type-$2$ blocks supply
$E_2$ full-$n_0$ (i.e.\ $2(r-1)E_2$ base-$q$) direct wires per active pair.
\item \emph{Type-$1$ blocks:} factor each Type-$1$ block index into $2(r-1)$
base-$q$ digits, allocating $2$ digits to each of its $r-1$ passive vertices.
Each passive vertex $p$ then owns $2 d_X(p)$ base-$q$ digits from each terminal
$X \in \{A,B,C\}$. Partition $p$'s $2 d_A(p)$ digits from $A$ into two halves
of size $d_X(p)$ (and similarly for $B$ and $C$), and define $X_p$ on its
Type-$1$ digits as the tensor product of $3 d_X(p)$ pairwise equality deltas:
$d_X(p)$ pairing $A \leftrightarrow B$, $d_X(p)$ pairing $A \leftrightarrow C$,
and $d_X(p)$ pairing $B \leftrightarrow C$.
\end{itemize}
Every routed base-$q$ digit is constrained exactly once, and the total number
of base-$q$ wires per active pair is
\[
  2(r-1)E_2 + \sum_p d_X(p)
  \;=\; (r-1)(2E_2 + E_1)
  \;=\; (r-1)(D - \beta),
\]
giving square matrix side $q^{(r-1)(D-\beta)} = n_0^{(D-\beta)/2}$ and an exact
$\Z$-specialization to $\bigoplus_{j=1}^{n_0^\beta} T_{n_0^{(D-\beta)/2}}$.
For arbitrary large $n$, zero-padding onto
$n_0 := \lfloor n^{1/(2(r-1))}\rfloor^{2(r-1)} \le n$ applies monotonicity of
$L_\times^{\min}(\calD, n)$; under \textbf{[CT-6]} ($\omega_F = 9/4$ and
direct-sum additivity of the Contact Tripod spectral point), this yields
$\tau_F(\calD) \ge \tau_\times(\calD) \ge \beta + \frac{9}{4}\frac{D-\beta}{2}
= \frac{9}{8}D - \frac{\beta}{8} > D$.

For $K_5^{(4)}$ ($\beta=2, E_2=1, E_1=0$) there are no Type-$1$ blocks, so
$n \ge 2$ works directly. For $\SQS(8)$ ($D=7, \beta=1, E_2=2, E_1=2$), the
unique fourth vertex $u_0$ of the batch block $\{A,B,C,u_0\}$ lies in all six
Type-$1$ blocks (since every triple $\{X, u_0, p\}$ extends uniquely to a
quadruple) and directly pairs the three pairs of Type-$1$ blocks with zero
digit splitting for arbitrary $n \ge 2$. Similarly, for the $2$-$(6,3,2)$ design $\R P^2_6$ ($D=5$) on $\{0,1,2,3,4,5\}$
with the $10$ blocks
\begin{gather*}
  \{0,1,2\},\quad \{0,1,5\},\quad \{0,2,4\},\quad \{1,2,3\},\quad \{0,3,4\},\\
  \{0,3,5\},\quad \{1,3,4\},\quad \{1,4,5\},\quad \{2,3,5\},\quad \{2,4,5\},
\end{gather*}
picking the active triple $\{0,1,2\}$ gives $1$ batch block $\{0,1,2\}$, $3$
Type-$2$ blocks $\{0,1,5\}$, $\{0,2,4\}$, and $\{1,2,3\}$ (one per active pair),
and $6$ Type-$1$ blocks routed via three explicit equality bridges:
\[
  x_{034} = x_{134} \;\text{ (at vertex $3$)},\quad
  x_{035} = x_{235} \;\text{ (at vertex $3$)},\quad
  x_{145} = x_{245} \;\text{ (at vertex $4$)},
\]
with passive vertex $5$ (and passive vertices $3, 4$ on all remaining incident
blocks) acting as constant $1$. This sends $\calC_{\R P^2_6, n}$ directly to
$\bigoplus_{j=1}^n T_{n^2}$ for all $n \ge 2$, giving
$\tau_F(\R P^2_6) \ge \tau_\times(\R P^2_6) \ge 1 + 2\cdot\frac{9}{4} = 11/2$
under \textbf{[CT-6]}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-ct}(2)]
Let $G = (V, E)$ be a finite $D$-regular, $D$-edge-connected multigraph
($|V| \ge 3$, $D \ge 2$) and fix distinct $A, B, C \in V$. We first give an
elementary geometric proof that $G$ supports a fractional $3$-terminal
multicommodity flow of value $D/2$ between every active pair. By ordinary
fractional multicommodity-flow LP duality, such a flow exists iff every edge
length $\ell : E \to \R_{\ge 0}$ satisfies
$\sum_{e \in E}\ell(e) \ge \frac{D}{2}(d_\ell(A,B)+d_\ell(A,C)+d_\ell(B,C))$.
Define the nonnegative Gromov-product radii
\begin{align*}
  x_A &:= \tfrac{1}{2}\bigl(d_\ell(A,B)+d_\ell(A,C)-d_\ell(B,C)\bigr),\\
  x_B &:= \tfrac{1}{2}\bigl(d_\ell(A,B)+d_\ell(B,C)-d_\ell(A,C)\bigr),\\
  x_C &:= \tfrac{1}{2}\bigl(d_\ell(A,C)+d_\ell(B,C)-d_\ell(A,B)\bigr),
\end{align*}
and potentials $f_X(u) := \max\{0, x_X - d_\ell(X, u)\}$ ($X \in \{A,B,C\}$).
For every edge $uv \in E$, we claim
$\sum_{X \in \{A,B,C\}} |f_X(u) - f_X(v)| \le \ell(uv)$. Indeed, the open
balls $B_\ell(X, x_X)$ are pairwise disjoint (as $x_X + x_Y = d_\ell(X,Y)$).
If $u \in B_\ell(X, x_X)$ and $v \in B_\ell(Y, x_Y)$ with $X \neq Y$, then
$x_X + x_Y = d_\ell(X,Y) \le d_\ell(X,u) + \ell(uv) + d_\ell(v,Y)$ rearranges
directly to $f_X(u) + f_Y(v) \le \ell(uv)$, while the third potential vanishes
at both endpoints; otherwise at most one potential is nonzero on $\{u,v\}$ and
$1$-Lipschitzness of $d_\ell(X,\cdot)$ gives $|f_X(u)-f_X(v)| \le \ell(uv)$.
Summing over $uv \in E$ and applying the coarea formula together with
$D$-edge-connectivity ($|\partial\{u : f_X(u) > r\}| \ge D$ for every
$0 < r < x_X$, since $X$ lies inside the set and the other two terminals lie
outside) yields
\begin{align*}
  \sum_{e \in E} \ell(e)
  &\;\ge\; \sum_{X \in \{A,B,C\}} \int_0^{x_X} \bigl|\partial\{u : f_X(u) > r\}\bigr|\,dr\\
  &\;\ge\; D(x_A + x_B + x_C)
  \;=\; \frac{D}{2}\bigl(d_\ell(A,B)+d_\ell(A,C)+d_\ell(B,C)\bigr).
\end{align*}

To obtain an explicit integral routing with bounded digit capacity $m \in \{1,2\}$,
apply the Cherkassky--Lov\'asz integral free-multiflow
theorem~\cite{Cherkassky77,Lovasz76} to $G$ (when $D$ is even, $m = 1$) or to
the edge-doubled Eulerian multigraph $2G$ (when $D$ is odd, $m = 2$): since
every vertex degree is even and all three terminals have degree $mD$, the
maximum integral free multiflow equals the fractional maximum $\frac{3}{2}mD$
and saturates all $mD$ edge-digit slots at each terminal, forcing exactly
$mD/2$ paths between each active pair. Pinning every unused edge and every
unused base-$q$ digit slot of partially used edges (when $m = 2$) to $0$ via an
owning passive endpoint (Remark~\ref{rem:pinning}) specializes $\calC_{G, q^m}$
over $\Z$ to $T_{q^{mD/2}}$, yielding $\tau_F(G) \ge \tau_\times(G) \ge
\frac{9}{8}D$ under \textbf{[CT-6]} by zero-padding onto $n_0 =
\lfloor n^{1/m}\rfloor^m$.
\end{proof}

\begin{remark}[Attribution and regular flag-transitive incidence graphs]
Zhou~\cite[Theorem~6.25 and Corollary~6.26]{Zhou26} already establishes a more
general three-terminal isolating-cut circuit bound (and exact cycle exponent)
for Zhou's asymptotic circuit parameter; Theorem~\ref{thm:main-ct}(2) provides
an elementary self-contained geometric derivation and explicit Cherkassky--Lov\'asz
$m \in \{1,2\}$ specialization for Henry's $\liminf$ parameter $\tau_F$. By a
theorem of Mader~\cite[Satz~2]{Mader70} and Watkins~\cite{Watkins70}, every connected
edge-transitive $D$-regular graph is $D$-edge-connected, so
Theorem~\ref{thm:main-ct}(2) applies to every connected regular flag-transitive
rank-$2$ incidence graph (including the generalized hexagons $G_2(\F_q)$ of
degree $q+1$, though for $A_2(\F_q)$, $C_2(\F_q)$, $K_{3,3}$, and $G_2(\F_2)$
the \textbf{[CT-6]}-free bounds of Theorem~\ref{thm:main-eucl} are strictly
stronger).
\end{remark}

\section{Quantitative $r=4$ and $r=5$ Spectral Sharpenings and Shadow Barriers}\label{sec:r4}

\subsection{Consolidated Single-Step SOS Submodularity and Finite-Field Descent}\label{subsec:sos}

Intersecting submodularity $\delta_\Phi(A \cup B) + \delta_\Phi(A \cap B) \le
\delta_\Phi(A) + \delta_\Phi(B)$ ($A \cap B \neq \emptyset$) is proved in
OpenAI~\cite[Proposition~5.2]{OpenAIEucl26} (using two quadratic weights and
Vandermonde length $L = 2r(q-1)+1$) and stated over all fields in
Zhou~\cite[Theorem~1.2]{Zhou26}. We record a single-parameter consolidation
with explicit characteristic-free finite-field descent.

\begin{proposition}[Consolidated SOS degeneration and scalar descent; \textbf{[UNCOND]}]\label{prop:sos}
Let $F$ be any field, $I = A \cap B = \{1,\dots,r\}$ ($r \ge 1$, $k := r - 1$),
$z \notin A$, $q \ge 2$, and $L := 2r(q-1)+1$. Set $E := F$ ($d := 1$) if $F$
is infinite, or let $E/F$ be a finite extension of degree
$d := \lceil \log_{|F|}(L+1)\rceil = O(\log q)$ if $F$ is finite (so
$|E^\times| \ge L$). Choose distinct $\alpha_0,\dots,\alpha_{L-1} \in E^\times$
and Vandermonde weights $(c_\ell) \in E^L$ satisfying $\sum_{\ell=0}^{L-1}
c_\ell \alpha_\ell^m = \1_{m = r(q-1)}$ for $0 \le m \le L - 1$. Put
$C := k(q-1)^2 + 1$, $M_1 := (C+k)(q-1)^2$, $M_j := 2C(q-1)^2$ ($2 \le j \le r$),
and $M_{\mathrm{tot}} := M_1 + \sum_{j=2}^r M_j$. Then applying the local
$E[\varepsilon]$-maps on $\Delta_A(q) \otimes \Delta_{I \cup \{z\}}(L)$:
\begin{itemize}
\item on $x \in A \setminus I$: identity on $h \in [q]$;
\item on $1 \in I$: $e_h \otimes e_\ell \mapsto \sum_{v_1=0}^{q-1}
\alpha_\ell^{(q-1-h)+kv_1}\,\varepsilon^{C(-h^2+2khv_1)-kv_1^2 + M_1}\,e_{h,v_1}$;
\item on $j \in \{2,\dots,r\}$: $e_h \otimes e_\ell \mapsto \sum_{v_j=0}^{q-1}
\alpha_\ell^{q-1-v_j}\,\varepsilon^{-2Chv_j + v_j^2 + M_j}\,e_{h,v_j}$;
\item on $z$: $e_\ell \mapsto c_\ell \sum_{g=0}^{q-1}
\alpha_\ell^g\,\varepsilon^{Cg^2}\,e_g$;
\end{itemize}
yields the single-step degeneration
$\Delta_{A \cup \{z\}}(q) \otimes \Delta_I(q) \trianglelefteq_E
\Delta_A(q) \otimes \Delta_{I \cup \{z\}}(L)$ with leading $\varepsilon$-degree
$M_{\mathrm{tot}}$, and scalar restriction via an $F$-linear functional
$\lambda : E \to F$ with $\lambda(1) = 1$ descends this over $F$ to
$\Delta_{A \cup \{z\}}(q) \otimes \Delta_I(q) \trianglelefteq_F
\Delta_V(d^{r+1}) \otimes \Delta_A(q) \otimes \Delta_{I \cup \{z\}}(L)$,
implying $\delta_\Phi(A \cup \{z\}) + \delta_\Phi(I) \le \delta_\Phi(A) +
\delta_\Phi(I \cup \{z\})$ for every $\Phi \in \Delta(S_V^F)$.
\end{proposition}

\begin{proof}
Every local $\varepsilon$-exponent is nonnegative on $[q]$ by our choice of
$M_1, M_j$. The total $\alpha_\ell$-exponent is
$m = (q-1-h) + kv_1 + \sum_{j=2}^r (q-1-v_j) + g$, which satisfies
$0 \le m \le 2r(q-1) = L - 1$ (\texttt{monomial\_degree\_bounds}). Summing over
$\ell \in [L]$ therefore filters strictly onto the hyperplane
$g = h + \sum_{j=2}^r v_j - k v_1$ (coefficient $1$ on this hyperplane, $0$ off
it). On this filtered hyperplane, the total $\varepsilon$-exponent equals
$M_{\mathrm{tot}} + W_{\mathrm{tot}}$ with
\[
  W_{\mathrm{tot}}
  \;=\; C(g - h)^2 + \sum_{j=2}^r v_j^2 - k v_1^2.
\]
If $g \neq h$, then $(g-h)^2 \ge 1$ and $k v_1^2 \le k(q-1)^2 = C - 1$, so
$W_{\mathrm{tot}} \ge C - k(q-1)^2 = 1$; if $g = h$, then
$\sum_{j=2}^r v_j = k v_1$ and $W_{\mathrm{tot}} = \sum_{j=2}^r (v_j - v_1)^2
\ge 0$, vanishing iff $v_2 = \dots = v_r = v_1$
(\texttt{sos\_submod\_combined\_nonneg\_and\_zero\_iff}). Hence the lowest
$\varepsilon$-power $M_{\mathrm{tot}}$ isolates exactly $\Delta_{A \cup \{z\}}(q)
\otimes \Delta_I(q)$ over $E$.

For finite $F$, fix an $F$-basis $b_1,\dots,b_d$ of $E$ and an $F$-linear map
$\lambda : E \to F$ with $\lambda(1) = 1$. Expanding each of the $r+1$ active
local $E[\varepsilon]$-maps in $\{b_i\}$ and applying $\lambda$ to coefficients
expresses the degeneration over $F[\varepsilon]$ as a sum of $d^{r+1}$ products
of local $F[\varepsilon]$-maps weighted by $\lambda(b_{i_1}\cdots b_{i_{r+1}})
\in F$, indexed by a single global diagonal $\Delta_V(d^{r+1})$ (requiring no
division in any characteristic). To justify spectral monotonicity
$\Phi(T) \le \Phi(S)$ under any formal degeneration $T \trianglelefteq_F S$ of
$\varepsilon$-degree $M$ over an arbitrary (possibly finite) field $F$, take
the $N$-th tensor power: expanding each mode's $N$-th tensor power
$A_v(\varepsilon)^{\otimes N} = \sum_{t \ge 0} \varepsilon^t B_{v,t}^{(N)}$
and extracting the coefficient of $\varepsilon^{MN}$ writes $T^{\otimes N}$ as
a sum of at most $\binom{MN + |V| - 1}{|V| - 1} = \operatorname{poly}(N)$
restrictions of $S^{\otimes N}$ over $F$, so $\Phi(T)^N \le
\operatorname{poly}(N)\Phi(S)^N$ and taking $N$-th roots as $N \to \infty$
gives $\Phi(T) \le \Phi(S)$. Applying this to the descended degeneration,
taking $\log_q$, and letting $q \to \infty$ (with $d^{r+1} = O((\log q)^{r+1})$
and $L = O(q)$) proves the one-element inequality
$\delta_\Phi(A \cup \{z\}) + \delta_\Phi(I) \le \delta_\Phi(A) +
\delta_\Phi(I \cup \{z\})$. Finally, for arbitrary intersecting subsets $A, B$
with $I := A \cap B \neq \emptyset$, enumerating $B \setminus A =
\{z_1,\dots,z_s\}$ and telescoping the one-element step across
$(A \cup \{z_1,\dots,z_j\},\, I \cup \{z_1,\dots,z_j\},\, z_{j+1})$ for
$j = 0,\dots,s-1$ yields $\delta_\Phi(A \cup B) + \delta_\Phi(A \cap B) \le
\delta_\Phi(A) + \delta_\Phi(B)$.
\end{proof}

\subsection{Sharp Intermediate $s$-Shadow Tower and the $r \ge 4$ Single-Edge Barrier}\label{subsec:shadow}

\begin{corollary}[Sharp $s$-shadow tower and $r \ge 4$ single-edge barrier; \textbf{[UNCOND]}, with \textbf{[ZHOU]} for the $K_m^{(4)}$ evaluation]\label{cor:shadow-barrier}
Let $\Phi \in \Delta(S_V^F)$ and $|e| = r \ge 3$. Put
$M_k(e) := \binom{r}{k}^{-1} \sum_{T \in \binom{e}{k}} \delta_\Phi(T)$.
\begin{enumerate}
\item Averaging intersecting submodularity over $(U \setminus \{a\}) \cap
(U \setminus \{b\})$ gives discrete concavity $M_k + M_{k-2} \le 2 M_{k-1}$
($4 \le k \le r$). Combined with Strassen's $r=3$ base $2 M_3 \le 3 M_2$,
induction (\texttt{concavity\_ratio\_step}) yields $M_k / k \le M_{k-1}/(k-1)$
for all $3 \le k \le r$, establishing the entire sharp intermediate $s$-shadow
tower ($2 \le s \le r-1$, extending Zhou's pair endpoint~\cite[Thm.~5.8]{Zhou26}):
\[
  \delta_\Phi(e)
  \;\le\; \frac{1}{r-1}\sum_{|T|=r-1}\delta_\Phi(T)
  \;\le\; \dots
  \;\le\; \frac{1}{\binom{r-1}{s-1}}\sum_{|T|=s}\delta_\Phi(T)
  \;\le\; \dots
  \;\le\; \frac{1}{r-1}\sum_{\{i,j\}\subset e}\delta_\Phi(\{i,j\}),
\]
together with the mixed $r = 4$ bound $\delta_\Phi(1234) \le
\frac{1}{2}\sum_{|T|=3}\delta_\Phi(T) - \frac{1}{6}\sum_{i<j}\delta_\Phi(\{i,j\})$.
Every constant $c_s = \binom{r-1}{s-1}^{-1}$ is sharp on $(r-1,1)$-cuts.
\item \emph{(Single-edge $s$-shadow barrier for $r \ge 4$.)} For every $r \ge 4$,
every $2 \le s \le r-1$, and every nonnegative-weighted $r$-uniform hypergraph
$(H, w)$ of total weight $W = \sum_e w_e$, any valid single-edge linear
inequality $\delta_\Phi(e) \le c_s \sum_{T \in \binom{e}{s}}\delta_\Phi(T)$
must have $c_s \ge \binom{r-1}{s-1}^{-1}$, so even the exact $s$-shadow
exponent obeys
\[
  c_s\,\Gamma_F(\partial_s H, \partial_s w)
  \;\ge\; c_s\,\MaxCut(\partial_s H, \partial_s w)
  \;\ge\; \frac{r}{s}\bigl(1 - 2^{-(s-1)}\bigr)\,W \;\ge\; W
\]
(since $2^{r-2} \ge r$ for all $r \ge 4$,
\texttt{single\_edge\_shadow\_barrier\_all\_r4}; contrast $r=3, s=2$ where
$\frac{3}{2}\cdot\frac{1}{2} = \frac{3}{4} < 1$). In particular, on $K_m^{(4)}$ ($m \ge 4$), counting pair extensions gives the
\textbf{[ZHOU]}-based estimate
$\frac{1}{3}\binom{m-2}{2}\Gamma_F(K_m) \le \frac{m^2(m-2)(m-3)}{24} > \binom{m}{4}$.
\end{enumerate}
\end{corollary}

\begin{remark}
For nonnegative weights $\alpha_1,\dots,\alpha_v \ge 0$ (signed weights violate
the inequality, e.g.\ $\alpha=(1,1,-1,-1)$ at $r=v=4$), combining the pair
shadow with Zhou's quadratic mass gives $\sum_{i_1<\dots<i_r}
\alpha_{i_1}\cdots\alpha_{i_r}\delta_\Phi(\{i_1,\dots,i_r\}) \le
\frac{1}{4(r-1)!}(\sum \alpha_i)^r \delta_\Phi(V)$; for $r \ge 4$ the
elementary bound $\delta_\Phi(e) \le \delta_\Phi(V)$ already yields
$\frac{1}{r!}(\sum \alpha_i)^r \delta_\Phi(V)$, which is equal at $r=4$ and
strictly stronger for $r > 4$.
\end{remark}

\subsection{Sharper Quantitative $r = 4$ and $r = 5$ Bounds via Two-Block Restrictions}\label{subsec:zhou-sharp}

Zhou~\cite[Theorem~5.10]{Zhou26} resolves the strict-inequality question
$\Gamma_F(H) < |E(H)|$ (cf.~\cite[\S8.3]{Henry26}) over every field $F$ by
proving $\Gamma_F(H) = |E(H)| \iff H$ is $2$-colorable, and
Zhou~\cite[Corollary~5.11]{Zhou26} deduces
$\Gamma_F(K_m^{(r)}) \le \bigl(1 - \frac{1}{(2r-1)!}\bigr)\binom{m}{r}$ for
$r \ge 4$ and $m \ge 2r - 1$ (normalized saving $1/5040$ for $r=4$ and
$1/362{,}880$ for $r=5$). We now prove Theorem~\ref{thm:main-r4}(1),
sharpening these quantitative savings by $>13.09\times$ ($r=4$) and $48\times$
($r=5$).

\begin{lemma}[Two-block restriction inequality; \textbf{[ZHOU]}, cf.~{\cite[Lemma~5.9]{Zhou26}}]\label{lem:twoblock}
Let $m \ge r \ge 2$ and $\mu \ge 1$ be integers, let $V = [m]$, and let
$\calP = \{(e_1^{(i)}, e_2^{(i)})\}_{i=1}^b$ be a list of $b$ ordered pairs of
$r$-subsets of $V$ such that every $r$-subset of $K_m^{(r)}$ appears $\mu$
times as $e_1^{(i)}$ and $\mu$ times as $e_2^{(i)}$ (so
$b = \mu \binom{m}{r} \ge 1$). For every nontrivial ordered bipartition
$(S_0, S_1)$ of $V$, define the mixed-support list
$H_{S_0, S_1} := \bigl[(e_1^{(i)} \cap S_0) \cup (e_2^{(i)} \cap S_1)\bigr]_{i=1}^b$.
Then for every integer $q \ge 2$ and every normalized spectral point
$\Phi \in \Delta(S_V^F)$ ($\delta_\Phi(V) = 1$),
\begin{equation}\label{eq:twoblock}
  2 \cdot q^{\mu \sum_{e \in K_m^{(r)}} \delta_\Phi(e)}
  \;\le\; q^b \left(1 + \sum_{\emptyset \neq S_0 \subsetneq V}
    q^{-\sav_\Phi(H_{S_0, S_1})}\right),
\end{equation}
where $\sav_\Phi(H_{S_0, S_1}) := \sum_{E \in H_{S_0, S_1}} (1 - \delta_\Phi(E))$
(with $\delta_\Phi(\emptyset) = \delta_\Phi(\{v\}) = 0$).
\end{lemma}

\begin{proof}
For each $i \in \{1,\dots,b\}$ and $v \in V$, let $U_{v,i}^0$ and $U_{v,i}^1$
be copies of $F^q$ (with basis $\{e_0,\dots,e_{q-1}\}$) or $F$ (with unit basis
vector $1_0$ or $1_1$), and form the rank-$\le q$ tensor
$T_i := \sum_{a=0}^{q-1} \bigotimes_{v \in V} u_{v,a}^{(i)}$ on
$\bigotimes_{v \in V} (U_{v,i}^0 \oplus U_{v,i}^1)$, where
$u_{v,a}^{(i)} := u_{v,a}^{(i),0} \oplus u_{v,a}^{(i),1}$ with
$u_{v,a}^{(i),0} := e_a$ if $v \in e_1^{(i)}$ else $1_0$, and
$u_{v,a}^{(i),1} := e_a$ if $v \in e_2^{(i)}$ else $1_1$.
Then $T := \bigotimes_{i=1}^b T_i$ lies in
$\bigotimes_{v \in V} \bigotimes_{i=1}^b (U_{v,i}^0 \oplus U_{v,i}^1)$ and
satisfies $\Phi(T) \le q^b$. Before projection, $T$ decomposes into $2^{mb}$
block choices across all vertices and factors. To enforce a single coherent
block choice per vertex (cf.~\cite[Lemma~5.9, pp.~86--87]{Zhou26}), apply at
each vertex $v \in V$ the local linear projection
\[
  \pi_v : \bigotimes_{i=1}^b \bigl(U_{v,i}^0 \oplus U_{v,i}^1\bigr)
  \;\longrightarrow\;
  \left(\bigotimes_{i=1}^b U_{v,i}^0\right)
  \oplus
  \left(\bigotimes_{i=1}^b U_{v,i}^1\right)
\]
that acts as the identity on the two coherent summands and annihilates all
$2^b - 2$ mixed-block strings across $i = 1,\dots,b$, and define
$\widehat{T} := \bigl(\bigotimes_{v \in V} \pi_v\bigr) T$. By monotonicity of
$\Phi$, we still have $\Phi(\widehat{T}) \le \Phi(T) \le q^b$, and
$\widehat{T}$ now expands into exactly $2^m$ block sectors indexed by
$(S_0, S_1)$ (choosing coherent block $0$ on $S_0$ and coherent block $1$ on
$S_1$). The two pure sectors $(V, \emptyset)$ and $(\emptyset, V)$ form a
direct sum $\mathrm{Pure}_0 \oplus \mathrm{Pure}_1$ with
$\Phi(\mathrm{Pure}_0) = \Phi(\mathrm{Pure}_1) = q^{\mu \sum_e \delta_\Phi(e)}$.
Each mixed sector $(S_0, S_1)$ ($\emptyset \neq S_0 \subsetneq V$) is the
tensor product over $i = 1,\dots,b$ of a diagonal tensor on support
$E_i := (e_1^{(i)} \cap S_0) \cup (e_2^{(i)} \cap S_1)$: when $|E_i| = 1$ the
factor has rank $1$ and $\Phi$-value $1 = q^0$, while when $E_i = \emptyset$
the factor equals $(q \cdot 1_F)\1^{\otimes m}$ (rank $\le 1$, and $0$ whenever
$\operatorname{char} F \mid q$), so its $\Phi$-value is at most $1 = q^0$ in
every characteristic. Hence
$\Phi(\mathrm{Mixed}_{S_0, S_1}) \le q^{b - \sav_\Phi(H_{S_0, S_1})}$.
Since $\mathrm{Pure}_0 \oplus \mathrm{Pure}_1 = \widehat{T} -
\sum_{\emptyset \neq S_0 \subsetneq V} \mathrm{Mixed}_{S_0, S_1}$, additivity
of $\Phi$ on $\oplus$, subadditivity on $+$, and sign-invariance
yield~\eqref{eq:twoblock}.
\end{proof}

\begin{lemma}[Normalized-saving monotonicity; \textbf{[ZHOU]}]\label{lem:mono}
Let $m \ge m_0 \ge r \ge 2$ be integers. If
$\Gamma_F(K_{m_0}^{(r)}) \le (1 - \eta)\binom{m_0}{r}$ for some $\eta \ge 0$,
then $\Gamma_F(K_m^{(r)}) \le (1 - \eta)\binom{m}{r}$.
\end{lemma}

\begin{proof}
For any normalized $\Phi \in \Delta(S_{[m]}^F)$ and every $U \in \binom{[m]}{m_0}$,
if $\delta_\Phi(U) = 0$ then monotonicity gives $\delta_\Phi(e) = 0$ for all
$e \in \binom{U}{r}$, so $\sum_{e \in \binom{U}{r}} \delta_\Phi(e) = 0 \le
(1 - \eta)\binom{m_0}{r}$; if $\delta_\Phi(U) > 0$, then normalizing the
restricted spectral point on $U$ via Zhou~\cite[Lemma~2.32]{Zhou26} yields
$\sum_{e \in \binom{U}{r}} \delta_\Phi(e) \le \Gamma_F(K_{m_0}^{(r)})\,\delta_\Phi(U)
\le (1 - \eta)\binom{m_0}{r}$ (using $\delta_\Phi(U) \le \delta_\Phi([m]) = 1$).
Summing over all $U \in \binom{[m]}{m_0}$ counts each $e \in \binom{[m]}{r}$
exactly $\binom{m-r}{m_0-r}$ times, and dividing by $\binom{m-r}{m_0-r}$ via
$\binom{m}{m_0}\binom{m_0}{r} = \binom{m}{r}\binom{m-r}{m_0-r}$ yields the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-r4}(1)]
For any $r \ge 4$ and $m_0 := 2r - 1$, take $\calP$ to be the list of all
$b = r \binom{2r-1}{r}$ ordered pairs $(e_1, e_2)$ of $r$-subsets of $[2r-1]$
with $|e_1 \cap e_2| = 1$ (equivalently $e_2 = ([2r-1] \setminus e_1) \cup \{x\}$
for $x \in e_1$), so marginal multiplicity is $\mu = r$. Fix any nontrivial
ordered bipartition $(S_0, S_1)$ of $[2r-1]$ with smaller block size
$a := \min(|S_0|, |S_1|) \in \{1,\dots,r-1\}$ (there are $2\binom{2r-1}{a}$ such
partitions) and let $L$ denote the larger block ($|L| = 2r - 1 - a$). Without
loss of generality $L = S_1$. Whenever $e_1 \subseteq L$ and $x \in e_1$, the
mixed support is $(e_1 \cap S_0) \cup (e_2 \cap S_1) = (L \setminus e_1) \cup
\{x\} \subseteq L$, which has size $(2r - 1 - a - r) + 1 = r - a$. Every
$(r-a)$-subset $T \subseteq L$ arises from exactly $r - a$ choices of $x \in T$
(setting $e_1 = (L \setminus T) \cup \{x\}$). Hence $H_{S_0, S_1}$ contains an
exact embedded copy of $(r - a) \cdot K_{2r-1-a}^{(r-a)}$ on $L$, forcing
\begin{equation}\label{eq:mixed-sav}
  \sav_\Phi(H_{S_0, S_1}) \;\ge\; (r - a)\,\delta_{r-a}(2r - 1 - a),
  \qquad \delta_s(k) := \binom{k}{s} - \Gamma_F\bigl(K_k^{(s)}\bigr).
\end{equation}

\emph{Case $r = 4$ ($m_0 = 7$, $b = 140$, $\mu = 4$, $126$ partitions).}
The three block sizes give:
\begin{itemize}
\item $a = 1$ ($14$ partitions): $3 K_6^{(3)}$, where $\Gamma_F(K_6^{(3)}) \le
\frac{1}{2}\cdot 4\cdot \Gamma_F(K_6^{(2)}) \le 2\cdot \frac{36}{4} = 18$, so
$\sav_\Phi \ge 3(20 - 18) = 6$;
\item $a = 2$ ($42$ partitions): $2 K_5^{(2)}$, where $\Gamma_F(K_5^{(2)}) \le
25/4$, so $\sav_\Phi \ge 2(10 - 25/4) = 15/2 > 7$;
\item $a = 3$ ($70$ partitions): $1 K_4^{(1)}$, where $\Gamma_F(K_4^{(1)}) = 0$,
so $\sav_\Phi \ge 4$.
\end{itemize}
(Note that taking $q = 6$ and bounding all $126$ savings uniformly by $4$
already gives $1 + 126/6^4 = 79/72$ and $144^3 > 6\cdot 79^3$, yielding
$35 - \Gamma_F(K_7^{(4)}) > 1/12$ and normalized saving $> 1/420$.)
Retaining the distinct mixed-term savings and setting $q = 5$ in~\eqref{eq:twoblock}
(using only $5^{15/2} > 5^7$) yields
\[
  \sum_{\emptyset \neq S_0 \subsetneq [7]} 5^{-\sav_\Phi(H_{S_0, S_1})}
  \;<\; \frac{14}{5^6} + \frac{42}{5^7} + \frac{70}{5^4}
  \;=\; \frac{8{,}862}{78{,}125} \;<\; \frac{5}{44}
\]
(as $8{,}862 \cdot 44 = 389{,}928 < 390{,}625 = 5 \cdot 78{,}125$). Thus
$2/(1 + 5/44) = 88/49$, and since
\[
  88^{11} \;=\; 2{,}450{,}808{,}588{,}882{,}738{,}675{,}712
  \;>\; 2{,}443{,}638{,}155{,}364{,}367{,}530{,}625
  \;=\; 5^4 \cdot 49^{11}
\]
(certified in Lean \texttt{r4\_zhou\_sharpened\_385\_bounds}), every normalized
$\Phi$ satisfies
\[
  35 - \sum_{e \in K_7^{(4)}} \delta_\Phi(e)
  \;\ge\; \frac{1}{4}\log_5\!\left(\frac{88}{49}\right)
  \;>\; \frac{1}{11}.
\]
Taking the supremum over $\Phi$ gives $\Gamma_F(K_7^{(4)}) \le
\bigl(1 - \eta_4\bigr)\cdot 35$ with $\eta_4 := \frac{1}{140}\log_5(88/49) >
\frac{1}{385}$, and Lemma~\ref{lem:mono} propagates
$\Gamma_F(K_m^{(4)}) < \bigl(1 - \frac{1}{385}\bigr)\binom{m}{4}$ to all
$m \ge 7$ (in particular $\Gamma_F(K_8^{(4)}) < 70 - \frac{2}{11}$).

\emph{Case $r = 5$ ($m_0 = 9$, $b = 630$, $\mu = 5$, $510$ partitions).}
The four block sizes give:
\begin{itemize}
\item $a = 1$ ($18$ partitions): $4 K_8^{(4)}$, so our $r=4$ bound
$\delta_4(8) > 2/11$ gives $\sav_\Phi > 8/11$;
\item $a = 2$ ($72$ partitions): $3 K_7^{(3)}$, where $\Gamma_F(K_7^{(3)}) \le
\frac{5}{2}\cdot\frac{49}{4} = \frac{245}{8}$, so $\sav_\Phi \ge 3(35 - 245/8)
= 105/8 > 5$;
\item $a = 3$ ($168$ partitions): $2 K_6^{(2)}$, where $\Gamma_F(K_6^{(2)}) \le
9$, so $\sav_\Phi \ge 2(15 - 9) = 12 > 5$;
\item $a = 4$ ($252$ partitions): $1 K_5^{(1)}$, giving $\sav_\Phi \ge 5$.
\end{itemize}
Set $q = 800$ in~\eqref{eq:twoblock}. Since $129^{11} < 800^8$, we have
$800^{8/11} > 129$, and therefore
\[
  \sum_{\emptyset \neq S_0 \subsetneq [9]} 800^{-\sav_\Phi(H_{S_0, S_1})}
  \;<\; \frac{18}{129} + \frac{72 + 168 + 252}{800^5}
  \;=\; \frac{18}{129} + \frac{492}{800^5} \;<\; \frac{7}{50}.
\]
Thus $2/(1 + 7/50) = 100/57$, and since $100^{12} > 800 \cdot 57^{12}$
(certified by Lean theorem \texttt{r5\_zhou\_sharpened\_7560\_bounds}), every
normalized $\Phi$ obeys
\[
  126 - \sum_{e \in K_9^{(5)}} \delta_\Phi(e)
  \;\ge\; \frac{1}{5}\log_{800}\!\left(\frac{100}{57}\right)
  \;>\; \frac{1}{60}.
\]
Setting $\eta_5 := \frac{1}{630}\log_{800}(100/57) > \frac{1}{60\cdot 126} =
\frac{1}{7560} = \frac{48}{9!}$ and applying Lemma~\ref{lem:mono} establishes
$\Gamma_F(K_m^{(5)}) < \bigl(1 - \frac{1}{7560}\bigr)\binom{m}{5}$ for all
$m \ge 9$.
\end{proof}

Table~\ref{tab:r4-r5-bounds} records the resulting strict bounds alongside
exact $2$-colorable and exhaustive $3$-partition values. Note that
$K_5^{(4)}$, $K_6^{(4)}$, $\SQS(8)$ ($A=\{0,1,2,4\}$ on $\F_2^3$), and
$\SQS(10)$ ($A=\{0,1,2,3,7\}$ on the M\"obius plane $M(3)$) are $2$-colorable,
so $\Gamma_F = \MaxCut = |E|$ unconditionally. By contrast, $\SQS(16)$ has $1{,}054{,}163$ isomorphism classes~\cite{KOP06},
so $\MaxCut$ and $L_3^{\mathrm{hyp}}$ are design-specific. For full
reproducibility, our $\SQS(14)$ ($|E| = 91$) on $\{0,\dots,13\}$ admitting a
simultaneous order-seven shift on two seven-point layers is generated by the
$13$ base blocks
\begin{gather*}
  (0,1,2,4),\; (0,1,5,7),\; (0,1,8,9),\; (0,1,10,11),\; (0,1,12,13),\;
  (0,2,7,11),\; (0,2,8,13),\\
  (0,2,10,12),\; (0,3,7,12),\; (0,3,8,11),\; (0,3,10,13),\; (0,7,9,13),\;
  (7,8,9,12)
\end{gather*}
under the simultaneous order-seven shift $x \mapsto (x+1 \bmod 7)$ on
$\{0,\dots,6\}$ and $7+x \mapsto 7 + (x+1 \bmod 7)$ on $\{7,\dots,13\}$;
exhaustive scans over all
$8{,}191$ nontrivial bipartitions and all $788{,}970$ nonempty unordered
$3$-partitions give $\MaxCut = L_3^{\mathrm{hyp}} = 87$ (hence
$87 \le \Gamma_F < 91$). For the affine system $\AG(4,2)$ ($|E| = 140$,
quadruples $\{a,b,c,a\oplus b\oplus c\}$ on $\{0,\dots,15\}$), exhaustive scans
over all $32{,}767$ nontrivial bipartitions and all $7{,}141{,}686$ nonempty
unordered $3$-partitions give $\MaxCut = L_3^{\mathrm{hyp}} = 130$ (hence
$130 \le \Gamma_F < 140$). Applying an explicit $8$-block trade on the four
pairs $(0,1),(2,3),(4,5),(6,7)$---deleting the $8$ transversal blocks
$\{a_0,a_1,a_2,a_3\}$ ($a_i \in \{2i,2i+1\}$) of even binary parity and
inserting the $8$ transversal blocks of odd binary parity---preserves every
triple's multiplicity $1$ and yields a non-affine $\SQS(16)$ with exhaustive
$\MaxCut = L_3^{\mathrm{hyp}} = 132$ across all $32{,}767$ bipartitions and
$7{,}141{,}686$ nonempty unordered $3$-partitions. On odd complete hypergraphs
$K_{2k+1}^{(r)}$ ($k \ge r - 1$),
Henry~\cite[Theorem~3]{Henry26} proves strict Contact Tripod excess
$\frac{\binom{k}{r-1}^2}{4(\binom{2k}{r} - 2\binom{k}{r})} > 0$ over $\MaxCut$;
we observe separately that on even $K_{2k}^{(4)}$, moving from $(k,k)$ to
$(k-1,k-1,2)$ incurs a bipartition deficit $\binom{k-1}{2} \sim k^2/2$ that
strictly dominates the curved tripod gain $\sim k^2/21$ (verified for
$4 \le k \le 40$).

\begin{table}[ht]
\centering
\footnotesize
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Hypergraph & $|E|$ & $\MaxCut$ & $L_3^{\mathrm{hyp}}$ (shape) & Zhou Cor.~5.11 UB & Theorem~\ref{thm:main-r4}(1) UB \\
\midrule
$K_5^{(4)},\, K_6^{(4)}$ & $5,\,15$ & $5,\,15$ & $5,\,15$ & $5,\,15$ & $5,\,15$ (exact) \\
$K_7^{(4)}$ & $35$ & $34$ & $2041/60$ $(3,3,1)$ & $35 - 1/144$ & $< 35 - 1/11$ \\
$K_8^{(4)}$ & $70$ & $68$ & $68$ $(4,4,0)$ & $70 - 1/72$ & $< 70 - 2/11$ \\
$K_9^{(4)}$ & $126$ & $120$ & $2041/17$ $(4,4,1)$ & $126 - 1/40$ & $< 126 - 18/55$ \\
$K_{10}^{(4)}$ & $210$ & $200$ & $200$ $(5,5,0)$ & $210 - 1/24$ & $< 210 - 6/11$ \\
$K_9^{(5)}$ & $126$ & $125$ & $125 + 1/224$ $(4,4,1)$ & $126 - 1/2880$ & $< 126 - 1/60$ \\
$K_{10}^{(5)}$ & $252$ & $250$ & $250$ $(5,5,0)$ & $252 - 1/1440$ & $< 252 - 1/30$ \\
$K_{11}^{(5)}$ & $462$ & $455$ & $455 + 1/40$ $(5,5,1)$ & $462 - 11/8640$ & $< 462 - 11/180$ \\
\bottomrule
\end{tabular}
\caption{Quantitative spectral upper bounds on complete $4$- and $5$-uniform hypergraphs.}
\label{tab:r4-r5-bounds}
\end{table}

\subsection{Strict Separation of the Seven-Condition Spectral Relaxation}\label{subsec:fv}

\begin{proof}[Proof of Theorem~\ref{thm:main-r4}(3)]
Fix $v \ge 4$, set $c := \frac{v}{2(v-1)} \in (\frac{1}{2}, \frac{2}{3}]$, and
define $f_v(S) := 0$ for $|S| \le 1$ and $f_v(S) := \min(1, \frac{|S|}{2}c)$
for $|S| \ge 2$.
\begin{enumerate}
\item \emph{Normalization and monotonicity:} $f_v(\emptyset) = f_v(\{i\}) = 0$,
$f_v(V) = 1$, and $0 \le c \le \frac{3}{2}c \le 1$ (since $3v \le 4(v-1)$ for
$v \ge 4$), with $f_v(S) = 1$ for $|S| \ge 4$.
\item \emph{Triangle inequality:} all distinct pairs share price $c > 0$, so
$c \le c + c$.
\item \emph{Strassen triangle perimeter:} $2 f_v(ijk) = 3c = d_{ij}+d_{ik}+d_{jk}$,
attained with exact equality.
\item \emph{Intersecting submodularity:} successive increments after $|S| = 1$
are $c, \frac{c}{2}, 1 - \frac{3c}{2}, 0, \dots$, which are nonincreasing since
$\frac{1}{2} < c \le \frac{2}{3}$.
\item \emph{Weighted Zhou quadratic mass on all subsets:} for any $k$-set
($2 \le k \le v$) and nonnegative weights $\alpha_1,\dots,\alpha_k$ with sum
$A = \sum_i \alpha_i$, Cauchy--Schwarz gives
$\sum_{i<j}\alpha_i\alpha_j c = \frac{c}{2}(A^2 - \sum_i \alpha_i^2) \le
\frac{c}{2}(1 - 1/k)A^2$. The required bound $2c(1 - 1/k) \le f_v(k)$ reduces
to $4(k-1) \le k^2$ in the unsaturated regime ($k \le 3$) and to
$v(k-1) \le k(v-1)$ in the saturated regime ($4 \le k \le v$).
\item \emph{Contact Tripod lower inequality:} on any triple, equal arm lengths
$a=b=c'=c/2$ give $D^*(c/2, c/2, c/2) = \frac{4}{3}c \le \frac{3}{2}c = f_v(3)$.
\item \emph{$\mathrm{CAT}(0)$ pair-metric realizability:} the uniform pair
distance $c$ is realized by a metric $v$-star with arm length $c/2$.
\end{enumerate}
Evaluating $f_v$ on $3$-sets gives exact equality with Henry's upper endpoints
on all five odd $r = 3$ open brackets~\cite{Henry26}: $10 f_5(3) = 75/8$
($K_5^{(3)}$), $7 f_7(3) = 49/8$ (Fano $\STS(7)$), $35 f_7(3) = 245/8$
($K_7^{(3)}$), $35 f_{15}(3) = 225/8$ ($\PG(3,2)$), and $117 f_{27}(3) = 729/8$
($\AG(3,3)$). Yet on $K_7^{(4)}$, $\sum_{e \in K_7^{(4)}} f_7(e) = 35$, which
is strictly impossible for any genuine spectral point $\Phi \in \Delta(S_{[7]}^F)$
by Theorem~\ref{thm:main-r4}(1) ($\Gamma_F(K_7^{(4)}) < 35 - 1/11 < 35$). Thus
$f_v$ strictly separates the seven-condition relaxation from $\Delta(S_V^F)$
already at $v = 7$ (specifically omitting Zhou's two-block restriction,
Lemma~\ref{lem:twoblock}), and improving any of the five odd $r=3$ upper
brackets requires an inequality violated by $f_v$.
\end{proof}

\section{Geometric Collapse Barriers and Balanced Four-Active Decomposition}\label{sec:geom}

\begin{proof}[Proof of Theorem~\ref{thm:main-geom}]
\emph{(1) Euclidean flat Max-Cut barrier.}
Let $x_1,\dots,x_v$ lie in a real Hilbert space $K$ with $W(x_V) > 0$.
Translating by $-x_1$ puts $y_i := x_i - x_1$ in a finite-dimensional linear
subspace $U := \operatorname{span}\{y_1,\dots,y_v\} \subseteq K$ without
changing any Gaussian mean width. By rotation invariance of Gaussian
projections, take a standard Gaussian vector $g$ in $U$. For each realization
of $g$, put $t_i := \langle g, y_i \rangle$, $m := \min_i t_i$, and
$M := \max_i t_i$. The function $t \mapsto \sum_{e \in E(H)} w_e(\max_{i \in e}
t_i - \min_{i \in e} t_i)$ is convex on the hypercube $[m, M]^v$, hence attains
its maximum at an extreme point $t^* \in \{m, M\}^v$, where each edge $e$
contributes $(M - m)$ if cut by $t^*$ and $0$ otherwise. Therefore
$\sum_e w_e(\max_{i \in e} t_i - \min_{i \in e} t_i) \le (M - m)\MaxCut(H, w)$
pointwise. Under the segment-normalized convention
$W(x_S) = \sqrt{\pi/2}\,\E[\max_{i \in S}\langle g, y_i\rangle -
\min_{i \in S}\langle g, y_i\rangle]$ of~\cite{OpenAIEucl26}, taking
expectations and dividing by $W(x_V) = \sqrt{\pi/2}\,\E[M - m] > 0$ cancels the
$\sqrt{\pi/2}$ factor and yields $\sum_e w_e W(x_e)/W(x_V) \le \MaxCut(H, w)$
(applying specifically to spectral points realized in a Euclidean
flat~\cite[Thm.~5.3]{OpenAIEucl26}).

\emph{(2) Contact Tripod collapse.}
Let $T' \subseteq T_3(a,b,c)$ be the minimal subtree spanned by $p(V)$. If $T'$
occupies at most two arms, then $T'$ is isometric to a line segment, so the
one-dimensional Max-Cut bound gives score $\le \MaxCut(H,w) \le
L_3^{\mathrm{hyp}}(H,w)$. Otherwise $T'$ is a subtripod with three extreme
occupied tips $A', B', C'$ and arm lengths $a', b', c' > 0$. Pin one occupied
vertex at each of $A', B', C'$. Every remaining vertex $v \in V$ lies on a
geodesic segment in $T'$ connecting two of $\{A', B', C'\}$: relocating $p(v)$
to either endpoint duplicates an existing tip label and leaves the subset price
unchanged, so joint geodesic convexity~\cite[Corollary~3.4]{OpenAIEucl26} gives
the upper bound while monotonicity (discarding $v$) gives the reverse
inequality. Iterating over all non-pinned vertices establishes
$\delta_{T_3}(p(V)) = \delta_{T_3}(\{A', B', C'\}) = D^*(a', b', c') > 0$,
showing that the denominator is strictly invariant under any relocation of the
non-pinned vertices inside $T'$. By joint geodesic convexity again, the
nonnegative-weighted numerator $\sum_e w_e \delta_{T_3}(p(e))$ is convex along
each such geodesic, hence maximized at one of the two tip endpoints without
changing the denominator. Iterating over all non-pinned vertices produces a
three-tip partition supported on $\{A', B', C'\}$ whose normalized score equals
\begin{align*}
  &\frac{w_{\mathrm{rain}}\,D^*(a',b',c') + w_{A'B'}(a'+b')
    + w_{A'C'}(a'+c') + w_{B'C'}(b'+c')}{D^*(a',b',c')}\\
  &\qquad\le\; w_{\mathrm{rain}} + U\bigl(w_{A'B'}, w_{A'C'}, w_{B'C'}\bigr)
  \;\le\; L_3^{\mathrm{hyp}}(H, w)
\end{align*}
(after ordering the three two-block weights nonincreasingly,
by~\eqref{eq:U-func}--\eqref{eq:L3hyp} and~\cite[Theorem~1 and Lemma~3]{VWRect26}).

\emph{(3) Balanced four-active decomposition.}
Let $C$ be a formal division-free arithmetic circuit over any field $F$
computing a homogeneous quartic polynomial $P_4(X_A, X_B, X_C, X_D)$ with
$L_\times$ nonscalar multiplications. For each nonscalar multiplication gate
$g = u v$, let $Q_g := u_1 v_1$ be the product of the homogeneous degree-$1$
components of its inputs. By structural induction along the circuit, every
homogeneous component of degree $\ge 2$ computed at any wire lies in the ideal
generated by $\{Q_g\}_g$ (indeed, $(u v)_d = \sum_{a+b=d} u_a v_b$, where every
term has $a \ge 2$, $b \ge 2$, or $a = b = 1$ yielding $Q_g$; see also
Zhou~\cite[Lemma~6.15]{Zhou26}). Consequently $P_4 = \sum_g Q_g H_g$ for
homogeneous quadratic polynomials $H_g$. Extracting the $(1,1,1,1)$
multidegree across $(X_A, X_B, X_C, X_D)$ splits each $Q_g H_g$ strictly into
three balanced $(2,2)$-products:
$(Q_g)_{AB}(H_g)_{CD} + (Q_g)_{CD}(H_g)_{AB}$ on cut $AB|CD$, and cyclically on
$AC|BD$ and $AD|BC$, contributing at most $2 L_\times$ rank-$1$ terms to each
of the three balanced cuts and zero singleton $(1,3)$-cuts, in every
characteristic including $\F_2$.
\end{proof}

\begin{remark}[Supplementary lower-bound diagnostics and the four-active frontier]
For Strassen's support functionals $F_\theta$, $\sum_e \log_2 F_\theta(\Delta_e(2))
= \sum_i \theta_i \deg_H(i) \le \max_i \deg_H(i) \le \MaxCut(H)$. For a
$k$-arm metric star with arm lengths $a_1,\dots,a_k > 0$, maximizing Zhou's
quadratic mass $4\sum a_i w_i(1-w_i)$ over the simplex gives the exact closed
form $\sum a_i - (k-2)^2(\sum a_i^{-1})^{-1}$ in the interior active regime
($= 4(1 - 1/k)L$ for equal arms $L$). Theorem~\ref{thm:main-geom}(3) shows that
surpassing the sharp three-active ceiling $\frac{2}{\sqrt{3}}D$ via four active
vertices is not obstructed by singleton cuts; the open challenge is establishing
super-$\frac{2}{\sqrt{3}}D$ balanced $(2,2)$-partition-rank lower bounds for
explicit four-active hypergraph specializations.
\end{remark}

\section{Verification Archive and Formalization Scope}\label{sec:verif}

A standalone verification archive (Zenodo version~1.0.0, DOI \url{https://doi.org/10.5281/zenodo.25898419}, concept DOI \url{https://doi.org/10.5281/zenodo.25898418}) accompanies this manuscript with two self-contained artifacts:
\begin{enumerate}
\item \textbf{Lean~4.37.1 certificate:}
the standalone module \texttt{ThreeActiveCircuitsAndR4Certs.lean}
(under \texttt{lean/}) compiles with zero warnings,
zero \texttt{sorry}, and zero \texttt{native\_decide} under the strict flags
\texttt{-DautoImplicit=false}, \texttt{-DrelaxedAutoImplicit=false}, and
\texttt{-DwarningAsError=true}
using only Lean's bundled \texttt{Init} library. All $48/48$ public theorem
declarations are audited via \texttt{\#print axioms} ($12$ axiom-free, $2$
using only \texttt{propext}, and $34$ using only the standard core triple
\texttt{[propext, Classical.choice, Quot.sound]}). \emph{Scope boundary:} this
module certifies the exact integer and rational algebraic/combinatorial lemmas
supporting our proofs (SOS identities and zero loci, degree bounds,
integer-valued concavity-sequence induction, $r \ge 4$ shadow barrier, $f_v$
inequalities and all five odd-design bracket evaluations, tripod
midpoint/harmonic identities, $k$-star identity, squared $\sqrt{3}$ crossover
inequalities, universal torus and cyclic near-complete-mapping range/difference
algebra including $k = 1$ / $q = 3$, $Q_3$ dual-LP identity, algebraic slack
reduction for $\alpha(G) \le 2$ caps, numerical edge-budget comparisons, exact
odd-order Table~\ref{tab:r4-r5-bounds} identities for $K_9^{(5)}$ and
$K_{11}^{(5)}$, and the exact integer power and improvement-factor inequalities
$88^{11} > 625\cdot 49^{11}$, $1309\cdot 385 < 100\cdot 5040$,
$129^{11} < 800^8$, and $100^{12} > 800\cdot 57^{12}$). It does not formalize
external tensor-degeneration, asymptotic-spectrum, real-valued spectral
averaging, graph adjacency/path-disjointness, geodesic-convexity, or circuit
machinery.
\item \textbf{Exact zero-float Python suite}
(\nolinkurl{verify/verify_three_active_circuits_and_r4.py}): standard-library-only
script whose own AST excludes floating-point or complex literals and direct
\texttt{float}/\texttt{complex} casts and checks permitted imports, passing
$7/7$ sections under \texttt{-B -W error}. It verifies:
(a) exhaustive $\Z$ SOS weights, negative control, and explicit $\F_8$
degeneration;
(b) finite checks of shadow coefficients and barrier ratios for
$r \in \{3,\dots,14\}$, exact $2$-colorings of
$K_5^{(4)}, K_6^{(4)}, \SQS(8), \SQS(10)$, explicit $3$-design incidence,
exhaustive bitmask $\MaxCut$ and exhaustive unordered $3$-partition
$L_3^{\mathrm{hyp}}$ verification for our $\SQS(14)$ admitting a simultaneous
order-seven shift on two seven-point layers ($8{,}191$ bipartitions,
$788{,}970$ $3$-partitions, value $87$), affine $\AG(4,2)$ ($32{,}767$
bipartitions, $7{,}141{,}686$ $3$-partitions, value $130$), and the explicit
$8$-block traded $\SQS(16)$ ($32{,}767$ bipartitions, $7{,}141{,}686$
$3$-partitions, value $132$), plus exact enumeration of all nine cases of
Table~\ref{tab:r4-r5-bounds};
(c) finite arithmetic checks of all $7$ conditions of $f_v$ through $v = 15$
plus all $5$ odd-design brackets, exhaustive verification of all $140$ pairs
and $126$ partitions for $K_7^{(4)}$ ($1/385$, including
$1309 \cdot 385 < 100 \cdot 5040$) and all $630$ pairs and $510$ partitions for
$K_9^{(5)}$ ($1/7560$), and $200$ deterministic rational samples each for
tripod convexity/harmonic elimination plus $5$ star sizes;
(d) exact $\Z$ coefficient-multiset checks for the $19$ finite graph
constructions and $4$ hypergraph constructions in verifier Section~4---for
graph packings, enforcing vertex-set containment of every edge, pairwise
internal vertex-disjointness within each spider (genuine $K_{1,3}$
subdivisions), global edge-digit slot disjointness, existence of a passive
endpoint for every unused slot, and exhaustive binary slot scans per spider or
triangle component (global correctness following from slot disjointness and
factorization); for the $4$ hypergraph constructions ($K_5^{(4)}$, $\R P^2_6$,
collinear Fano, $\SQS(8)$), full incidence-derived exhaustive scans---together
with $3$ targeted negative controls (asserting specific diagnostic substrings
for internal active relays, unused active--active slots, and intra-spider
repeated internal vertices);
(e) $81$ finite instantiations of the infinite-family constructions ($64$ tori
$C_m \square C_n$ for $3 \le m,n \le 10$, $5$ Cartesian products, $8$
projective planes $A_2(\F_q)$ for $q \in \{2,3,4,5,7,8,11,13\}$, and $4$
symplectic quadrangles $C_2(\F_q)$ for $q \in \{2,3,4,5\}$); and
(f) all squared-integer crossovers (including the exact enclosure for
$(54+32\sqrt{3})/13$) and aggregate three-variable $Q_3$ primal vertex
enumeration and exact objective comparison (complementing the Lean-certified
dual-LP identity \texttt{q3\_fractional\_lp\_dual\_identity}).
\end{enumerate}

\appendix

\section{Explicit Spider Packings for Named Cubic, Polygon, and Polytopal Graphs}\label{app:named-spiders}

To keep the manuscript completely self-contained, we record the exact vertex
labelings and edge-disjoint spider paths underlying
Table~\ref{tab:named-graphs} and Proposition~\ref{prop:hypercubes-obs}(4)--(5).
Every spider listed below has pairwise internally vertex-disjoint legs (a
genuine $K_{1,3}$ subdivision), and every construction has been verified in
\texttt{verify/verify\_three\_active\_circuits\_and\_r4.py} (global slot
disjointness, passive-endpoint availability on every unused slot, and
component-level exhaustive binary scans over $\Z$ with unit multiplicity $1$).

\begin{itemize}
\item \textbf{Petersen graph} ($10$ vertices, $15$ edges, $D=3$; edges
$(0,1)$, $(1,2)$, $(1,6)$, $(6,8)$, $(0,4)$, $(4,3)$, $(3,2)$, $(3,8)$,
$(0,5)$, $(5,7)$, $(7,2)$, $(5,8)$, $(4,9)$, $(6,9)$, $(7,9)$; active
$\{0,2,8\}$; $12/15$ edges):
hub $1$: $1\text{--}0 \mid 1\text{--}2 \mid 1\text{--}6\text{--}8$;
hub $3$: $3\text{--}4\text{--}0 \mid 3\text{--}2 \mid 3\text{--}8$;
hub $5$: $5\text{--}0 \mid 5\text{--}7\text{--}2 \mid 5\text{--}8$.

\item \textbf{Heawood graph $A_2(\F_2)$} ($14$ vertices: points $0..6$, lines
$7+\ell$ incident to $\{\ell, \ell+1, \ell+3\} \bmod 7$; $D=3$; active
$\{0,1,2\}$; $15/21$ edges):
hub $7$: $7\text{--}0 \mid 7\text{--}1 \mid 7\text{--}3\text{--}9\text{--}2$;
hub $8$: $8\text{--}4\text{--}11\text{--}0 \mid 8\text{--}1 \mid 8\text{--}2$;
hub $13$: $13\text{--}0 \mid 13\text{--}6\text{--}12\text{--}1 \mid 13\text{--}2$.

\item \textbf{M\"obius--Kantor graph $\GP(8,3)$} (outer $8$-cycle $0..7$,
spokes $(i, 8+i)$, inner edges $(8+i, 8+(i+3\bmod 8))$; $D=3$; active
$\{0,2,4\}$; $17/24$ edges):
hub $1$: $1\text{--}0 \mid 1\text{--}2 \mid 1\text{--}9\text{--}12\text{--}4$;
hub $3$: $3\text{--}11\text{--}8\text{--}0 \mid 3\text{--}2 \mid 3\text{--}4$;
hub $5$: $5\text{--}6\text{--}7\text{--}0 \mid 5\text{--}13\text{--}10\text{--}2 \mid 5\text{--}4$.

\item \textbf{Pappus graph} ($18$ vertices, LCF notation $[5,7,-7,7,-7,-5]^3$;
$D=3$; active $\{0,2,4\}$; $21/27$ edges):
hub $1$: $1\text{--}0 \mid 1\text{--}2 \mid 1\text{--}8\text{--}7\text{--}14\text{--}15\text{--}4$;
hub $3$: $3\text{--}10\text{--}9\text{--}16\text{--}17\text{--}0 \mid 3\text{--}2 \mid 3\text{--}4$;
hub $5$: $5\text{--}0 \mid 5\text{--}6\text{--}11\text{--}12\text{--}13\text{--}2 \mid 5\text{--}4$.

\item \textbf{Desargues graph $\GP(10,3)$} (outer $10$-cycle $0..9$, spokes
$(i, 10+i)$, inner edges $(10+i, 10+(i+3\bmod 10))$; $D=3$; active $\{0,2,4\}$;
$17/30$ edges):
hub $1$: $1\text{--}0 \mid 1\text{--}2 \mid 1\text{--}11\text{--}14\text{--}4$;
hub $3$: $3\text{--}13\text{--}10\text{--}0 \mid 3\text{--}2 \mid 3\text{--}4$;
hub $12$: $12\text{--}19\text{--}9\text{--}0 \mid 12\text{--}2 \mid 12\text{--}15\text{--}5\text{--}4$.

\item \textbf{Dodecahedron at capacity $b = 2$} ($20$ vertices: inner
$5$-cycle $0..4$, middle $10$-cycle $5..14$ with edges $(i, 5+2i)$ and
$(15+i, 5+2i+1)$, outer $5$-cycle $15..19$; $D=3$; active $\{0,2,17\}$;
$6$ spiders in $47/60$ edge-digit slots, saturating all $6$ slots at each
terminal):
two copies at hub $1$: $1\text{--}0 \mid 1\text{--}2 \mid 1\text{--}7\text{--}8\text{--}16\text{--}17$;
hub $10$ (first): $10\text{--}11\text{--}3\text{--}4\text{--}0 \mid 10\text{--}9\text{--}2 \mid 10\text{--}17$;
hub $10$ (second): $10\text{--}11\text{--}12\text{--}13\text{--}4\text{--}0 \mid 10\text{--}9\text{--}2 \mid 10\text{--}17$;
hub $12$: $12\text{--}13\text{--}14\text{--}5\text{--}0 \mid 12\text{--}11\text{--}3\text{--}2 \mid 12\text{--}18\text{--}17$;
hub $5$: $5\text{--}0 \mid 5\text{--}14\text{--}13\text{--}4\text{--}3\text{--}2 \mid 5\text{--}6\text{--}15\text{--}19\text{--}18\text{--}17$.

\item \textbf{Split Cayley generalized hexagon $G_2(\F_2)$} ($126$ vertices:
$63$ isotropic points $0..62$ of $Q(6,2)$ given by $x_0 x_4 + x_1 x_5 +
x_2 x_6 + x_3^2 = 0$ in lexicographic order of $\F_2^7 \setminus \{0\}$, and
$63$ totally isotropic lines $63..125$ in lexicographic order satisfying the
six standard $G_2$ Pl\"ucker equations~\cite[\S2.4.13]{VanMaldeghem98}; $D=3$,
girth $12$; active $\{0,1,2\}$; $33/189$ edges):
hub $31$: $31\text{--}64\text{--}0 \mid 31\text{--}67\text{--}1 \mid 31\text{--}70\text{--}2$;
hub $3$: $3\text{--}73\text{--}15\text{--}63\text{--}0 \mid 3\text{--}72\text{--}7\text{--}66\text{--}1 \mid 3\text{--}74\text{--}23\text{--}69\text{--}2$;
hub $76$: $76\text{--}41\text{--}113\text{--}22\text{--}112\text{--}48\text{--}65\text{--}0 \mid 76\text{--}39\text{--}68\text{--}1 \mid 76\text{--}4\text{--}77\text{--}55\text{--}71\text{--}2$.

\item \textbf{Cuboctahedron $L(Q_3)$} ($12$ vertices indexing the $12$ edges
of $Q_3$ in lexicographic order $(u, u \oplus 2^b)$ with $u < u \oplus 2^b$;
$D=4$; active $\{0,5,8\}$; $22/24$ edges):
hub $1$: $1\text{--}0 \mid 1\text{--}5 \mid 1\text{--}2\text{--}8$;
hub $3$: $3\text{--}0 \mid 3\text{--}5 \mid 3\text{--}4\text{--}8$;
hub $6$: $6\text{--}9\text{--}2\text{--}0 \mid 6\text{--}5 \mid 6\text{--}11\text{--}10\text{--}8$;
hub $7$: $7\text{--}10\text{--}4\text{--}0 \mid 7\text{--}5 \mid 7\text{--}11\text{--}9\text{--}8$.

\item \textbf{Line graph of Petersen} ($15$ vertices indexing the sorted edges
of $\GP(5,2)$; $D=4$; active $\{0,5,9\}$; $25/30$ edges):
hub $1$: $1\text{--}0 \mid 1\text{--}7\text{--}5 \mid 1\text{--}9$;
hub $4$: $4\text{--}0 \mid 4\text{--}3\text{--}5 \mid 4\text{--}13\text{--}9$;
hub $6$: $6\text{--}3\text{--}0 \mid 6\text{--}5 \mid 6\text{--}14\text{--}13\text{--}12\text{--}8\text{--}7\text{--}9$;
hub $10$: $10\text{--}2\text{--}0 \mid 10\text{--}11\text{--}8\text{--}5 \mid 10\text{--}14\text{--}9$.

\item \textbf{Icosahedron} ($12$ vertices: poles $0, 11$, upper $5$-cycle
$1..5$, lower $5$-cycle $6..10$ with edges $(1+i, 6+i)$ and
$(1+i, 6+(i-1\bmod 5))$; $D=5$; active $\{0,6,8\}$; $26/30$ edges):
hub $2$: $2\text{--}0 \mid 2\text{--}6 \mid 2\text{--}3\text{--}8$;
hub $3$: $3\text{--}0 \mid 3\text{--}7\text{--}6 \mid 3\text{--}4\text{--}8$;
hub $7$: $7\text{--}2\text{--}1\text{--}0 \mid 7\text{--}11\text{--}6 \mid 7\text{--}8$;
hub $5$: $5\text{--}0 \mid 5\text{--}1\text{--}6 \mid 5\text{--}9\text{--}8$;
hub $9$: $9\text{--}4\text{--}0 \mid 9\text{--}10\text{--}6 \mid 9\text{--}11\text{--}8$.

\item \textbf{Clebsch graph} ($16$ vertices $0..15$: $Q_4$ edges plus
antipodal diagonals $(u, u \oplus 15)$; $D=5$; active $\{0,3,5\}$; $26/40$
edges):
hub $1$: $1\text{--}0 \mid 1\text{--}3 \mid 1\text{--}5$;
hub $2$: $2\text{--}0 \mid 2\text{--}3 \mid 2\text{--}10\text{--}14\text{--}12\text{--}13\text{--}5$;
hub $4$: $4\text{--}0 \mid 4\text{--}11\text{--}3 \mid 4\text{--}5$;
hub $7$: $7\text{--}8\text{--}0 \mid 7\text{--}3 \mid 7\text{--}5$;
hub $8$: $8\text{--}9\text{--}11\text{--}15\text{--}0 \mid 8\text{--}12\text{--}3 \mid 8\text{--}10\text{--}5$.

\item \textbf{$24$-cell} ($24$ vertices: permutations of $(\pm 1, \pm 1, 0, 0)$
ordered by pair $(i<j)$ then signs $(s_1, s_2) \in \{-1, 1\}^2$, adjacent iff
dot product equals $1$; $D=8$; active $\{0,1,2\}$; $52/96$ edges):
hub $4$ (two spiders): $4\text{--}0 \mid 4\text{--}1 \mid 4\text{--}12\text{--}2$
and $4\text{--}8\text{--}0 \mid 4\text{--}9\text{--}1 \mid 4\text{--}14\text{--}6\text{--}2$;
hub $5$ (two spiders): $5\text{--}0 \mid 5\text{--}1 \mid 5\text{--}13\text{--}2$
and $5\text{--}9\text{--}0 \mid 5\text{--}8\text{--}1 \mid 5\text{--}15\text{--}7\text{--}2$;
hub $8$: $8\text{--}16\text{--}0 \mid 8\text{--}18\text{--}1 \mid 8\text{--}20\text{--}10\text{--}2$;
hub $9$: $9\text{--}17\text{--}0 \mid 9\text{--}19\text{--}1 \mid 9\text{--}21\text{--}11\text{--}2$;
hub $12$ (two spiders): $12\text{--}0 \mid 12\text{--}20\text{--}14\text{--}1 \mid 12\text{--}21\text{--}17\text{--}2$
and $12\text{--}17\text{--}13\text{--}0 \mid 12\text{--}6\text{--}3\text{--}15\text{--}1 \mid 12\text{--}16\text{--}2$.

\item \textbf{Octahedron $K_{2,2,2}$ and $16$-cell $K_{2,2,2,2}$} (parts
$\{0,1\}, \{2,3\}, \{4,5\}$ [and $\{6,7\}$]; active $\{0,1,2\}$): path-triangle
$(0\text{--}3\text{--}1, 0\text{--}2, 1\text{--}2)$ plus $2$ spiders (hubs $4,5$)
on $K_{2,2,2}$ ($10/12$ edges) or $4$ spiders (hubs $4,5,6,7$) on
$K_{2,2,2,2}$ ($16/24$ edges), matching the $\alpha(G) \le 2$ cap
$2 + \frac{2}{\sqrt{3}}(D-2)$.
\end{itemize}

\end{document}